%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{ef7e649d4e9f09163e7adfef1fc422137b171234d1f0dcfb23862730886a8947}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\Un}[1]{\mathrm U(#1)}
\newcommand{\Vz}{V_0}
\newcommand{\fro}[1]{\lVert #1\rVert_F^2}
\newcommand{\hsq}[1]{\lVert #1\rVert_2^2}
\newcommand{\hsi}[2]{(#1,#2)_2}
\newcommand{\dist}[2]{d(#1,#2)}
\newcommand{\dfc}[2]{D_{#1}(#2)}
\newcommand{\cmt}[2]{[#1,#2]}
\newcommand{\Cm}[1]{\mathcal C(#1)}
\newcommand{\Pj}[1]{P_{#1}}
\newcommand{\pj}[1]{p_{#1}}
\newcommand{\Id}{I}
\newcommand{\adj}[1]{#1^{*}}
\newcommand{\rst}[2]{#1|_{#2}}
\newcommand{\Gm}[1]{G(#1)}
\newcommand{\gd}[1]{F(#1)}
\newcommand{\mw}[2]{p_{#1}(#2)}
\newcommand{\Fr}[1]{\mathcal F_{#1}}
\newcommand{\Lf}[1]{L(#1)}
\newcommand{\Gr}[1]{\Gamma_{#1}}
\newcommand{\Ut}{\widetilde U}
\renewcommand{\Re}{\operatorname{Re}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\End}{End}

\title{Spectral gap and rank-metric repair for unitary commutants}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Rank-metric repair for unitary commutants}

\hypersetup{
  pdftitle={Spectral gap and rank-metric repair for unitary commutants},
  pdfauthor={Yifeng Li},
  pdfsubject={Let U(1), ..., U(h), h >= 1, be unitary N x N matrices with common commutant C, and let kappa > 0 be such that every complex N x N matrix T has a Z in C with kappa |T - Z|\textasciicircum 2 <= (1/h) sum\_j |U(j)T - TU(j)|\textasciicircum 2 in the Frobenius norm. We prove that every complex N x N matrix X has a Z in C with rank(X - Z) <= (4/(kappa h)) sum\_j rank(U(j)X - XU(j)). The tuple remains fixed and X need satisfy no norm bound. We obtain the corresponding invariant-subspace estimate with constant 2/(kappa h) in the dimension distance dim W + dim Y - 2 dim(W cap Y). Neither constant can be replaced by a smaller multiple of 1/(kappa h). The proof balances semistable subspaces by invertible elements of the commutant, decomposes arbitrary subspaces by invariant densities, and passes to graphs. The estimates are uniform in dimension and multiplicity and apply to finite-dimensional unitary representations of groups with a Kazhdan pair. The results are formalised in Lean 4 with Mathlib},
  pdfkeywords={spectral gap, commutant, rank metric, almost invariant subspaces, almost commuting matrices, unitary matrices, dimension expanders, formal verification}
}

\setlist[enumerate]{align=left}
\begin{document}
\maketitle

\begin{abstract}
Let $U_1,\dots,U_h$, $h\ge1$, be unitary $N\times N$ matrices with common commutant $\mathcal C$,
and let $\kappa>0$ be such that every complex $N\times N$ matrix $T$ has a $Z\in\mathcal C$ with
$\kappa\fro{T-Z}\le h^{-1}\sum_j\fro{U_jT-TU_j}$, where $\nrm{\cdot}_F$ is the Frobenius norm. We
prove that every complex $N\times N$ matrix $X$ has a $Z\in\mathcal C$ with
\[
\rank(X-Z)\le\frac4{\kappa h}\sum_{j=1}^h\rank(U_jX-XU_j).
\]
The tuple remains fixed and $X$ need satisfy no norm bound. We obtain the corresponding
invariant-subspace estimate with constant $2/(\kappa h)$ in the dimension distance
$\dim W+\dim Y-2\dim(W\cap Y)$. Neither constant can be replaced by a smaller multiple of
$1/(\kappa h)$. The proof balances semistable subspaces by invertible elements of
the commutant, decomposes arbitrary subspaces by invariant densities, and passes to graphs. The
estimates are uniform in dimension and multiplicity and apply to finite-dimensional unitary
representations of groups with a Kazhdan pair. The results are formalised in Lean~4 with Mathlib.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Projection comparison and the commutant loss}\label{sec:defs}

\input{sections/defs}

\input{sections/hilbert}

\section{Semistability and balancing}\label{sec:gram}

\input{sections/gram}

\input{sections/descent}

\input{sections/repair}

\input{sections/consequences}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. The rows name declarations of batch \texttt{B0139} of \cite{clarelab2026math} at
commit \texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0048/lean} of
\cite{li2026math}; the row of \cref{lem:weighted-minors} also names declarations of the copy of
batch \texttt{B0034} distributed with batch \texttt{B0139}, and the row of \cref{cor:kazhdan} also
declarations of the library \texttt{GroupApproximation}, which batch \texttt{B0139} distributes
under the Apache License~2.0, with modifications, from the repository
\href{https://github.com/SauersML/group-approximation}{\texttt{SauersML/group-approximation}} through
Peter Burton's repository
\href{https://github.com/peterburton1728/hyperlinear-not-sofic}{\texttt{hyperlinear-not-sofic}}, as
the file \path{batches/B0139/NOTICE} records.

A path such as \texttt{B0139/Commutant/Unitary.lean} denotes the file
\path{batches/B0139/B0139/Commutant/Unitary.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0139}, and the names in it are relative to the namespace \texttt{B0139}; in particular the
names in \texttt{B0139/Statements/Main.lean} are written with the prefix \texttt{Statements}. A path
such as \texttt{B0034/Height/CauchyBinet.lean} denotes the file
\path{batches/B0139/B0034/Height/CauchyBinet.lean} at the same commit, and the names in it are
relative to the namespace \texttt{B0034}. A path such as
\texttt{GroupApproximation/Kazhdan/Kazhdan.lean} denotes the file
\path{batches/B0139/GroupApproximation/Kazhdan/Kazhdan.lean} at the same commit. A path such as
\texttt{P0048/Theorems.lean} denotes the file \path{papers/P0048/lean/P0048/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0048}. The Mathlib version is the commit \texttt{fc4f59e5}
recorded in the file \path{batches/B0139/lake-manifest.json}.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
Let $U_1,\dots,U_h$ be unitary $N\times N$ matrices. The commutator map
$T\mapsto(U_jT-TU_j)_j$ vanishes exactly on the commutant of the tuple, and a spectral gap is a
quadratic lower bound for it off the commutant: there is a $\kappa>0$ such that every matrix $T$ has
a matrix $Z$ commuting with every $U_j$ with $\kappa\fro{T-Z}\le h^{-1}\sum_j\fro{U_jT-TU_j}$. Such bounds arise from property~(T): for a group with a finite Kazhdan pair they
hold for the images of a finite list containing the set of the pair under every finite-dimensional
unitary representation, with a constant that depends only on the pair and the length of the list
(\cref{cor:kazhdan}). The question of this paper is whether the quadratic bound controls the
commutator map in the rank metric, where a matrix that almost commutes with the tuple is one for
which every $U_jX-XU_j$ has small rank, with no restriction on its norm, and where the repair has
to keep every $U_j$ fixed.

The analogous question for subspaces asks for an invariant subspace near a subspace $W$ whose
translates $U_jW$ are close to $W$. For an irreducible unitary representation $\rho$ of a group generated by a finite set
$S$, Lubotzky and Zelmanov prove that every subspace $W$ of dimension at most half the ambient
dimension satisfies $\dim(W+\sum_{s\in S}\rho(s)W)\ge(1+\alpha^2/12)\dim W$, where $\alpha$ is a Kazhdan constant
of the conjugation action of $\rho(S)$ on trace-zero matrices
\cite[Definition~1.1, p.~1, and Proposition~2.1, p.~3]{LubotzkyZelmanov2008}. We prove that the
quadratic gap gives linear bounds in the rank metric for every tuple, reducible or not, with
constants $2/(\kappa h)$ and $4/(\kappa h)$ that depend on nothing else, so that along a family of
tuples with a uniformly positive gap they are uniform in $N$ and in the multiplicities of the
irreducible constituents, and that semistable subspaces expand at a rate given by $\kappa$.
Semistability means that the density of $W$ in every nonzero invariant subspace is at most its
density in the ambient space, with the dimension-zero case understood through \eqref{eq:S}.

\subsection{Main results}\label{sec:intro-results}

We equip the coordinate space $\Vz=\C^N$ with its standard Hermitian inner product, and a matrix
$M\in\Mat N$ acts on it by $x\mapsto Mx$. The squared Frobenius norm $\fro T$, the distance
$\dist WY=\dim W+\dim Y-2\dim(W\cap Y)$ of subspaces, invariance under a tuple of matrices and the
image $U_jW$ of $W$ under $U_j$ are those of \cref{def:notation}.

\begin{theorem}\label{thm:main}
Let $N,h\in\N$, let $U=(U_1,\dots,U_h)$ be a tuple of matrices in $\Mat N$ and let $\kappa\in\R$.
Assume that $h>0$, that $\kappa>0$, that $U_j\in\Un N$ for every $j$, and that for every
$T\in\Mat N$ there is a $Z\in\Mat N$ with $U_jZ=ZU_j$ for every $j$ and
\begin{equation}\label{eq:gap}
\kappa\fro{T-Z}\le\frac1h\sum_j\fro{U_jT-TU_j}.
\end{equation}
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item For every subspace $W\le\Vz$ there is a subspace $Y\le\Vz$ invariant under $U$ with
\begin{equation}\label{eq:M1}
\dist WY\le\frac2{\kappa h}\sum_j\dist W{U_jW}.
\end{equation}
\item For every $X\in\Mat N$ there is a $Z\in\Mat N$ with $U_jZ=ZU_j$ for every $j$ and
\begin{equation}\label{eq:M2}
\rank(X-Z)\le\frac4{\kappa h}\sum_j\rank(U_jX-XU_j).
\end{equation}
\item Let $W\le\Vz$ be a subspace with
\begin{equation}\label{eq:S}
N\dim(W\cap Y)\le\dim W\dim Y\quad\text{in }\N\text{ for every subspace }Y\le\Vz\text{ invariant under }U.
\end{equation}
Then
\begin{equation}\label{eq:M3}
\kappa h\dim W\,(N-\dim W)\le N\sum_j\dist W{U_jW}.
\end{equation}
\end{enumerate}
\end{theorem}

The proof is in \cref{sec:graphs}. Clause (a) does not require $\dim Y=\dim W$. Clause (b) imposes no additional
algebraic or norm constraint on $Z$ and no bound on the norm of $X-Z$; the matrix $X$ is arbitrary. Condition \eqref{eq:S} is
semistability of $W$ (\cref{def:notation}); it is tested on all invariant subspaces, including $0$
and $\Vz$. For $N\le1$ the three clauses are immediate: for every tuple $U$ of matrices in $\Mat N$,
every subspace $W\le\Vz$ is invariant under $U$ with $\dist WW=0$, every $X\in\Mat N$ satisfies
$U_jX=XU_j$ for every $j$, and $\dim W\,(N-\dim W)=0$.
Neither constant can be lowered: for $N=2$, $h=1$ and $U_1=\diag(1,-1)$, which satisfies
\eqref{eq:gap} with $\kappa=4$, \eqref{eq:M1} fails for some $W$ when $2$ is replaced by any
$c_1<2$, and \eqref{eq:M2} fails for some $X$ when $4$ is replaced by any $c_2<4$
(\cref{prop:sharpness}).

The operator forms of the three estimates (\cref{prop:induction,prop:commuting-repair,prop:expansion})
hold for tuples of unitaries of every finite-dimensional inner product space. Every tuple of $h>0$
unitaries of an inner product space has spectral gap $\kappa$ for some $\kappa>0$ (\cref{def:notation}).
We also prove expansion bounds for irreducible tuples
(\cref{cor:irreducible} below), a description of the gap by the orthogonal complement of the
commutant (\cref{lem:gap}), the passage of the gap and of the three bounds to diagonal copies
(\cref{lem:doubling}(g),(h)), repairs of almost intertwining maps between two unitary
representations whose direct sum has a gap (\cref{cor:intertwiners}), and, for a group with a
Kazhdan pair $(Q,\alpha)$ and a finite list containing $Q$, the constant $2/\alpha^2$ for subspaces
in every finite-dimensional unitary representation and the constant $4/\alpha^2$ for almost
intertwining maps (\cref{cor:kazhdan}). A diagonal $2\times2$ unitary with a small angle shows that
rank repair with constant $1$ under every finite amplification does not give a gap with a prescribed
$\kappa$ (\cref{prop:sharpness}(f)).

\subsection{Comparison with earlier work}\label{sec:intro-earlier}

Li, Qiao, Wigderson, Wigderson and Zhang define the dimension edge expansion of a tuple
$(B_1,\dots,B_d)$ of complex $n\times n$ matrices as the minimum, over subspaces $L\le\C^n$ with
$1\le\dim L\le n/2$, of the averaged sum $\sum_i\rank(B_i|_{L^\perp,L})/(d\dim L)$ of the ranks of
the compressions \cite[Definition~1.6]{LiQiaoWigdersonWigdersonZhang2025}, and compare it with
quantum edge expansion: for a doubly stochastic tuple, quantum edge expansion is at least half of the
spectral gap \cite[Theorem~1.9(2)]{LiQiaoWigdersonWigdersonZhang2025}, and for a unitary tuple it is
at most the dimension edge expansion \cite[Theorem~1.9(4)]{LiQiaoWigdersonWigdersonZhang2025}.

The difficulty for reducible tuples is the loss term $\hsq S$ of \cref{prop:exact-loss}, the
squared norm of the nonscalar part of the commutant projection of $\Pj W$. We remove this obstruction by
balancing $W$ under the invertible elements of the commutant whenever $W$ is semistable
(\cref{prop:expansion}). A filtration by invariant subspaces then yields repair for arbitrary $W$
(\cref{prop:induction}).

The following corollary bounds the increments $\dim(W+U_jW)-\dim W$; all its assertions except (c)
concern irreducible tuples.

\begin{corollary}\label{cor:irreducible}
Let $V$ be an inner product space, $h\in\N$ with $h>0$, $U=(U_1,\dots,U_h)$ a tuple of unitaries of
$V$ and $\kappa\in\R$ with $\kappa>0$ such that $U$ has spectral gap $\kappa$ (\cref{def:notation}).
Let $N=\dim V$ and let $W\le V$ be a subspace, $w=\dim W$.
\begin{enumerate}[label=(\alph*)]
\item If $N>0$ and $0$ and $V$ are the only subspaces of $V$ invariant under $U$, then
\[
\frac{\kappa h}2\,w\Bigl(1-\frac wN\Bigr)\le\sum_j\bigl(\dim(W+U_jW)-w\bigr).
\]
\item If $N>0$, $0$ and $V$ are the only subspaces of $V$ invariant under $U$, and $2w\le N$, then
\[
\frac{\kappa hw}4\le\sum_j\bigl(\dim(W+U_jW)-w\bigr).
\]
\item If $2\dim(W\cap Y)\le\dim Y$ for every subspace $Y\le V$ invariant under $U$, then
$\kappa hw\le2\dfc UW$.
\end{enumerate}
For the last three assertions let instead $V$ be an inner product space, $h\in\N$ with $h>0$, $U$ a
tuple of $h$ unitaries of $V$ and $\alpha\in\R$, and assume the hypothesis of \cref{lem:gap}(b). Let
$N=\dim V$, $W\le V$ and $w=\dim W$, and assume in each of them that $N>0$ and that $0$ and $V$ are
the only subspaces of $V$ invariant under $U$.
\begin{enumerate}[label=(\alph*),resume]
\item If $\alpha>0$ and $2w\le N$, then
\[
\frac{\alpha^2w}4\le\sum_j\bigl(\dim(W+U_jW)-w\bigr).
\]
\item There is a $j$ with $\frac{\alpha^2}2\,w\bigl(1-\frac wN\bigr)\le\dim(W+U_jW)-w$.
\item If $2w\le N$, there is a $j$ with $\frac{\alpha^2w}4\le\dim(W+U_jW)-w$.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $\dim U_jW=w$ (\cref{lem:standard}(c)), we have
$\dim(W+U_jW)-w=w-\dim(W\cap U_jW)=\tfrac12\dist W{U_jW}$, so the sum of the increments is
$\tfrac12\dfc UW$. If $0$ and $V$ are the only invariant subspaces, $W$ is semistable, since
\eqref{eq:S} reads $0\le0$ at $Y=0$ and $Nw\le wN$ at $Y=V$; then \cref{prop:expansion} gives
$\kappa hw(N-w)\le N\dfc UW$, which is (a) after division by $2N>0$, and (b) follows from (a) since
$1-w/N\ge\frac12$. Assertion (c) is \cref{prop:induction}(a) for $R=V$, and (d) is (b) for the
spectral gap $\kappa=\alpha^2/h>0$ given by \cref{lem:gap}(b).

For (e), a map $X$ commuting with $U$ is a multiple of $\Id$: $X-(\tr X/N)\Id$ commutes with $U$ and
has trace $0$, and for irreducible $U$ such a map is $0$, since an eigenspace of it is invariant. Hence
$T=\Pj W-(w/N)\Id$, which has $\tr T=w-w=0$, satisfies $\hsi XT=0$ for every such $X$; so
$(w/N)\Id$ is the commutant projection of $\Pj W$, and \cref{prop:exact-loss}(b) with $S=0$ gives
$\hsq T=w(1-w/N)$. If $T=0$ any $j$ will do. Otherwise the hypothesis
gives a $j$ with $\alpha^2\hsq T\le\hsq{U_jTU_j^{-1}-T}=\hsq{\Pj{U_jW}-\Pj W}$, and this is at most
$\dist W{U_jW}=2(\dim(W+U_jW)-w)$ by \cref{lem:proj-compare}. Assertion (f) follows from (e) as (b)
from (a).
\end{proof}

For a Kazhdan pair $(Q,\alpha)$, an irreducible unitary representation $\pi$ on $\C^n$ and a
subspace $W$ with $\dim W\le n/2$, the estimate
$\sum_{q\in Q}\bigl(\dim W-\dim(W\cap\pi(q)W)\bigr)\ge\alpha^2\dim W/4$ is stated in
\cite[Section~2, Remark~2.2]{SauersML2026Rounding}, by a comparison of projections in the
Hilbert--Schmidt norm; \cref{cor:irreducible}(d) is a bound of this form. The same note asks whether
property~(T) rounds almost invariant subspaces in normalised rank over $\mathbb F_2$, and its
Theorem~2.1 shows that it does not, already for exact representations of $EL_3(\mathbb F_2[t])$
\cite[Section~0 and Theorem~2.1]{SauersML2026Rounding}. \Cref{thm:main} concerns complex unitary
tuples and does not bear on that question.

Three recent works treat related questions with different hypotheses or conclusions. Alekseev, Liu
and Thom work with a unitary tuple $(u_1,\dots,u_h)$ in a tracial ultraproduct of matrix algebras.
Write $a\in(0,1)$ for their gap in \cite[(1.1), p.~2]{AlekseevLiuThom2026}, with the factor
$1/(4h)$, measured by the distance to the relative commutant. They prove that the relative commutant
is internal \cite[Theorem~B, p.~2]{AlekseevLiuThom2026}, and, for representatives $u_{j,n}$ of the
$u_j$, they construct unitaries $u^{\pm}_{j,n}$ with $\sum_{j,\pm}\nrm{u^\pm_{j,n}-u_{j,n}}_2^2\to0$
along the ultrafilter, in the norm of the normalised trace, that commute with a common partition of
unity by projections, such that the resulting $2h$-tuple on every nonzero block
has scalar gap at least $a^2/2^{28}$ in the sense of their Definition~4.1, p.~13 \cite[Theorem~A, p.~2, and Theorem~4.3, p.~14]{AlekseevLiuThom2026}.
Their conclusions concern chosen lifts in the ultraproduct and not a repair of a given finite tuple.

Ganz proves that two matrices over an arbitrary field whose commutator has small normalised rank
can both be changed by small normalised rank into commuting matrices, and that invertibility can be kept
\cite[Theorem~A, p.~3]{Ganz2026Rank}. With one matrix fixed, he proves that if the minimal polynomial
of $A$ is $\prod_ff^{e_f}$ with distinct monic irreducible polynomials $f$, then every $B$ has a $B'$
commuting with $A$ with $\rank(B-B')\le\rank(AB-BA)\sum_f(\deg f)\,e_f(e_f+1)/2$, and that $B'$ can be
taken invertible, at a larger cost, when $B$ is invertible \cite[Proposition~15.1]{Ganz2026Rank}.
Li proves that over every field a matrix $B$ with $\rank(AB-BA)=r$ has a matrix commuting with $A$
at rank distance at most $\binom{q+1}2r$, where $q=\deg\mu_A$, and an invertible one at rank
distance at most $\binom{q+2}3r$ when $B$ is invertible \cite[Theorem~3.1, p.~11]{Li2026Pairs}, and
deduces a repair of $B$ at rank distance below $\varepsilon n$ when $q$ is bounded and $r<\delta n$
\cite[Corollary~3.2, p.~11]{Li2026Pairs}; his Theorem~1.1 changes both matrices
\cite[Theorem~1.1, p.~2]{Li2026Pairs}.

Two results of the repository \cite{clarelab2026math} concern fixed inputs. For every field and all
$q,r\ge1$ there are matrices $A,B$ of size $rq(q+1)$ with $\mu_A=t^{2q}$ and $\rank(AB-BA)=r$ such
that every $B'$ commuting with $A$ has $\rank(B-B')\ge2r\lfloor q^2/4\rfloor$ \cite[batch
\texttt{B0099}, result \texttt{R0231}, commit \texttt{35fac199}, \texttt{Statements/Main.lean}, lines
63--74]{clarelab2026math}. Over every field and for every $n>0$ divisible by $4$ there are $n\times n$
matrices $y,z,X$ with $yz=zy$, $y^2=yz=z^2=0$, $Xy=yX$ and $\rank(Xz-zX)=1$ such that
$n\le4\rank(X-X')$ for every $X'$ commuting with $y$ and $z$ \cite[batch \texttt{B0134}, result
\texttt{R0330}, commit \texttt{886f343e}, \texttt{Statements/Main.lean}, lines 174--179]{clarelab2026math}.
\Cref{thm:main} gives a sufficient condition of another kind for repair with a fixed input: a gap of
a unitary tuple, with no invertibility clause. The repair constant requires no bound on the dimension
of the generated algebra, its number of irreducible constituents, or their multiplicities.

\subsection{Outline of the proof}\label{sec:intro-outline}

The proof works on an inner product space $V$ of dimension $N$ with a tuple $U$ of unitaries that
has spectral gap $\kappa$; a matrix tuple is the case $V=\C^N$ (\cref{def:notation}). The central
statement is the expansion estimate \cref{prop:expansion}, the operator form of
\cref{thm:main}(c). In \cref{sec:defs} the comparison $\hsq{\Pj A-\Pj B}\le\dist AB$
(\cref{lem:proj-compare}) gives $\hsq{\cmt{U_j}{\Pj K}}\le\dist K{U_jK}$. Applying the gap to
$\Pj K$ and its commutant projection $Z$ (\cref{lem:standard}(e)) yields the inequality
\eqref{eq:loss}, $\kappa h\hsq{\Pj K-Z}\le\dfc UK$, and the identities \eqref{eq:deviation} give
$\hsq{\Pj K-Z}=w(N-w)/N-s$ with $w=\dim K$ and $s=\hsq S$ for the deviation $S=Z-(w/N)\Id$
(\cref{prop:exact-loss}). Together they give $\kappa h\bigl(w(N-w)/N-s\bigr)\le\dfc UK$, the bound of
\cref{prop:expansion} up to the loss $s$. A commuting automorphism $g$ leaves the defect unchanged,
$\dfc U{gW}=\dfc UW$ (\cref{lem:standard}(c)), so it suffices to bound the defect of $gW$. For
semistable $W$, the remaining argument produces commuting automorphisms $g$ for which the loss $s$ of
$gW$ tends to zero.

\Cref{sec:gram} carries out this balancing. It measures $g$ by
$\Lf g=\log\gd{gc}-(w/N)\log\gd{ge}$, where $\gd{gc}$ and $\gd{ge}$ are the Gram determinants of the
images of an orthonormal basis $c$ of $W$ and $e$ of $V$. Their expansion in weighted squared minors
(\cref{lem:weighted-minors}), obtained from the Cauchy--Binet formula, reduces everything to the
eigenvalues of $\adj gg$, which commutes with $U$. At the cuts between distinct eigenvalues the
subspaces spanned by the trailing eigenvectors are invariant, semistability of $W$ forces enough
pivot rows in every leading block, and a compactness argument gives the lower bound
\eqref{eq:gram-lower} for $\Lf g$, uniformly in $g$ (\cref{prop:gram-lower}). In the other
direction, an exponential of the self-adjoint operator $S$, which commutes with $U$ and preserves
$\gd{ge}$, multiplies the Gram determinant of the basis of $gW$ by at most $1-s/(4w)$
(\cref{prop:descent}). Iterating against the lower bound proves \cref{prop:expansion}.

\Cref{sec:filtration} proves the operator form of \cref{thm:main}(a) by induction on the dimension
of an invariant subspace (\cref{prop:induction}). An invariant subspace $Y$ in which $W$ has maximal
density makes $W\cap Y$ semistable inside $Y$, so that \cref{prop:expansion} applies to the tuple
compressed to $Y$; \cref{lem:layers} splits $W$ along $Y$ and its orthogonal complement without
increasing the defect, and the induction continues on the orthogonal complement. In
\cref{sec:graphs} the gap passes to the doubled tuple on $V\oplus V$ (\cref{lem:doubling}), and the
graph $\Gr X$ of $X$ has defect $2\sum_j\rank\cmt{U_j}X$ (\cref{lem:graph}). Removing the vertical
part of an invariant subspace $Y$ near $\Gr X$ and extending the resulting partial map produces a
commuting graph $\Gr Z$ whose distance from $Y$ is at most $\dist{\Gr X}Y$. The triangle inequality
and the graph distance formula then give $\rank(X-Z)\le\dist{\Gr X}Y$ (\cref{prop:commuting-repair}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0139}{\texttt{B0139}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:main} is the result \texttt{R0336},
and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0048/lean}{\texttt{papers/P0048/lean}} of
\cite{li2026math}, which contains
\cref{cor:irreducible,lem:gap,prop:descent,cor:intertwiners,cor:kazhdan,prop:sharpness},
\cref{lem:standard}(c),(e) and \cref{lem:doubling}(g),(h). \Cref{app:lean} lists the declarations of every numbered statement.

%% file: sections/defs.tex
We write $\N=\{0,1,2,\dots\}$ and $\nset n=\{0,1,\dots,n-1\}$ for $n\in\N$. Wherever natural numbers
such as dimensions or ranks occur in an inequality between real numbers, they are regarded as real
numbers before any subtraction. For a real number $x$ we put $x/0=0$. Logarithms are natural, empty
sums are $0$, and empty products and the determinant of the empty matrix are $1$. A tuple of length
$h$ is indexed by $\{1,\dots,h\}$, sums over $j$ without bounds run over $j=1,\dots,h$, and an entry
that occurs several times in a tuple contributes to such a sum as often as it occurs.

Unless explicitly stated otherwise, vector spaces are finite-dimensional and complex, subspaces are
complex linear, and linear maps are complex linear. The definition of a Kazhdan pair uses arbitrary
real Hilbert spaces. We write $\dim$ for the complex dimension, $TW=\{Tw:w\in W\}$ for a linear map
$T\colon E\to F$ and a subspace $W\le E$, and $\rank T=\dim TE$; $W\cap Y$, $W+Y$ and $0$ are the
intersection, the sum and the zero subspace. An \emph{inner product space} is a finite-dimensional
complex inner product space, with inner product $\ip xy$ conjugate linear in $x$ and linear in $y$
and norm $\nrm x$. For a linear map $T$ of inner product spaces, $\adj T$ is its adjoint; a
\emph{unitary} of $E$ is a surjective linear map $A\colon E\to E$ with $\nrm{Ax}=\nrm x$ for every
$x$; $\Id$ is the identity and $\End(E)$ the space of linear maps $E\to E$. We occasionally fix an
orthonormal basis of a finite-dimensional inner product space. All Hilbert--Schmidt expressions below
are independent of this choice.

\begin{definition}\label{def:notation}
Let $N,h\in\N$ and let $E,F,V$ be inner product spaces.

For each inner product space $E$ we fix an orthonormal basis $e^E_1,\dots,e^E_n$, $n=\dim E$.
The \emph{squared Hilbert--Schmidt norm} of a linear map $T\colon E\to F$ and the
\emph{Hilbert--Schmidt pairing} of linear maps $S,T\colon E\to F$ are
\[
\hsq T=\sum_{i=1}^n\nrm{Te^E_i}^2\in\R,\qquad \hsi ST=\sum_{i=1}^n\ip{Se^E_i}{Te^E_i}\in\C,
\]
and $\tr T=\hsi{\Id}T$ for $T\in\End(E)$. The \emph{distance} of subspaces $W,Y$ of an inner product space
is the real number $\dist WY=\dim W+\dim Y-2\dim(W\cap Y)$. The ring $\Mat N$ consists of the complex
$N\times N$ matrices $T=(T_{ab})_{a,b\in\nset N}$, and the \emph{squared Frobenius norm} of $T$ is
$\fro T=\sum_{a\in\nset N}\sum_{b\in\nset N}\abs{T_{ab}}^2$. We equip the coordinate space
$\Vz=\C^N$ of functions $x\colon\nset N\to\C$ with its standard Hermitian inner product
$\ip xy=\sum_a\overline{x_a}y_a$, and a matrix $M\in\Mat N$ is the linear map $x\mapsto Mx$,
$(Mx)_a=\sum_bM_{ab}x_b$, of $\Vz$. Thus $MW$ and $\rank M$ are defined, $\adj M$ denotes the
conjugate transpose, $\Un N=\{U\in\Mat N:\adj UU=U\adj U=\Id\}$ is the unitary group, and every
notion defined below for linear maps of an inner product space applies to matrices.

Let $U=(U_1,\dots,U_h)$ be a tuple of unitaries of $V$. A subspace $Y\le V$ is \emph{invariant}
under $U$ if $U_jY\subseteq Y$ for every $j$; for a tuple of matrices in $\Mat N$, invariance of a
subspace of $\Vz$ is defined in the same way. A map $T\in\End(V)$ \emph{commutes} with $U$ if
$U_jT=TU_j$ for every $j$, and the \emph{commutant} of $U$ is the subspace
$\Cm U=\{T\in\End(V):T\text{ commutes with }U\}$ of $\End(V)$. For a unitary $A$ of $V$ and
$T\in\End(V)$ the \emph{commutator} is $\cmt AT=AT-TA$, and the \emph{defect} of a subspace $W\le V$
is the real number $\dfc UW=\sum_j\dist W{U_jW}$. For subspaces $W,Y$ with $Y\ne0$, the
\emph{density} of $W$ in $Y$ is $\dim(W\cap Y)/\dim Y$. With $N=\dim V$, a subspace $W\le V$ is
\emph{semistable} for $U$ if $N\dim(W\cap Y)\le\dim W\dim Y$ in $\N$ for every subspace $Y\le V$
invariant under $U$; for a subspace of $\Vz$ and a tuple of matrices in $\Mat N$, semistability is
defined in the same way.

For $\kappa\in\R$, the tuple $U$ has \emph{spectral gap} $\kappa$ if for every $T\in\End(V)$ there
is a $Z\in\End(V)$ that commutes with $U$ and satisfies
\[
\kappa\,\hsq{T-Z}\le\frac1h\sum_j\hsq{\cmt{U_j}T}.
\]
For a subspace $K\le V$ and $x\in V$ let $y$ be the unique element of $K$ with $\ip z{x-y}=0$ for
every $z\in K$. The \emph{orthogonal projection} onto $K$ is the linear map $\Pj K\colon V\to V$,
$\Pj Kx=y$, and the \emph{projection to} $K$ is the linear map $\pj K\colon V\to K$ with the same
values, regarded as a map into the inner product space $K$.
\end{definition}

The hypotheses $h>0$ and $\kappa>0$ are stated separately wherever they are used. A statement holds
\emph{under the gap hypotheses} if it is asserted for every inner product space $V$, every $h\in\N$
with $h>0$, every tuple $U$ of $h$ unitaries of $V$ and every real $\kappa>0$ such that $U$ has
spectral gap $\kappa$.

%% file: sections/hilbert.tex
The rest of this section collects standard facts, compares subspaces with their orthogonal
projections, and ends with the obstruction that the later sections remove
(\cref{prop:exact-loss}).

\begin{lemma}\label{lem:standard}
Let $E,F,G,V$ be inner product spaces, $h\in\N$ and $U$ a tuple of $h$ unitaries of $V$.
\begin{enumerate}[label=(\alph*)]
\item Let $(b_i)_{i\in\iota}$ and $(f_k)_{k\in\lambda}$ be orthonormal bases of $E$ and $F$, indexed
by finite sets, and let $S,T\colon E\to F$ be linear. Then
$\sum_i\abs{\ip{b_i}x}^2=\nrm x^2$ for $x\in E$,
$\sum_i\nrm{Tb_i}^2=\sum_k\nrm{\adj Tf_k}^2=\hsq T$ and
$\sum_i\ip{Sb_i}{Tb_i}=\sum_k\ip{\adj Tf_k}{\adj Sf_k}=\hsi ST$. Moreover $\hsq T\ge0$,
$\hsi TT=\hsq T$, $\hsq{\adj T}=\hsq T$, $\hsi{\adj T}{\adj S}=\hsi ST$, $\overline{\hsi ST}=\hsi TS$,
$\hsq{-T}=\hsq T$; the pairing is additive, subtractive and $\C$-linear in its second argument, and
$\hsq{S\pm T}=\hsq S+\hsq T\pm2\Re\hsi ST$. For linear $A\colon F\to G$ and $T'\colon E\to G$,
$\hsi{AS}{T'}=\hsi S{\adj AT'}$; if $\nrm{Av}\le\nrm v$ for every $v$, then $\hsq{AT}\le\hsq T$,
with equality if $\nrm{Av}=\nrm v$ for every $v$; for linear $B\colon G\to E$ with
$\nrm{\adj Bv}\le\nrm v$ for every $v$, $\hsq{TB}\le\hsq T$; and $\hsq{TB}=\hsq T$ for a unitary $B$
of $E$. For $A,B,T\in\End(V)$ and $c\in\C$,
$\tr(AB)=\hsi{\adj A}B$, $\tr(AB)=\tr(BA)$, $\hsi A{\adj B}=\hsi B{\adj A}$,
$\hsq{cT}=\abs c^2\hsq T$ and $\hsq{\Id}=\dim V$. With $n=\dim V$ and $V^n$ the inner product space
of $n$-tuples with $\ip xy=\sum_i\ip{x_i}{y_i}$, the map $J\colon\End(V)\to V^n$,
$JT=(Te^V_1,\dots,Te^V_n)$, is linear with $\ip{JS}{JT}=\hsi ST$; and $\hsq T=0$ implies $T=0$ for
$T\in\End(V)$.
\item For every subspace $L$ of $\End(V)$ and every $T\in\End(V)$ there is a $Z\in L$ with
$\hsi X{T-Z}=0$ for every $X\in L$.
\item For subspaces $A,B,C,W\le V$: $\dist AB=\dist BA\ge0$, $\dist AB=0$ if and only if $A=B$, and
$\dist AC\le\dist AB+\dist BC$;
$\dist{gA}{gB}=\dist AB$ for every invertible linear map $g\colon V\to V$; for every unitary $A'$
of $V$, $\dim A'W=\dim W$ and $\dist W{A'W}=2\dim W-2\dim(W\cap A'W)$; and $\dfc UW\ge0$, with
$\dfc U{gW}=\dfc UW$ for every invertible linear map $g\colon V\to V$ that commutes with $U$.
\item The subspaces $0$ and $V$ are invariant under $U$, and if $Y,Y'$ are invariant, so are
$Y\cap Y'$, $Y+Y'$ and $Y^\perp=\{u\in V:\ip zu=0\text{ for all }z\in Y\}$. If $Y$ is invariant,
then $U_jY=Y$ and $U_j^{-1}y\in Y$ for every $j$ and every $y\in Y$, and $\Pj Y$ commutes with $U$.
\item $\Id$ commutes with $U$; if $S,T\in\End(V)$ commute with $U$ and $c\in\C$, then $ST$, $S-T$,
$cT$ and $\adj T$ commute with $U$, and $U_j^{-1}Tv=TU_j^{-1}v$ for every $j$ and every $v\in V$. Call $Z\in\End(V)$ a
\emph{commutant projection} of $T\in\End(V)$ for $U$ if $Z$ commutes with $U$ and $\hsi X{T-Z}=0$
for every $X\in\End(V)$ that commutes with $U$. Every $T$ has a commutant projection, and two
commutant projections of the same $T$ are equal. If $Z$ is a commutant projection of $T$, then
$\tr Z=\tr T$, and if $Z'$ commutes with $U$, then $\hsq{T-Z}\le\hsq{T-Z'}$; and if $Z$ is a commutant projection of $T$ with
$\adj T=T$, then $\adj Z=Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are standard facts of finite-dimensional linear algebra: (a) follows by expanding in
orthonormal bases, (b) is orthogonal projection in $V^n$ onto $J(L)$, (c) uses
$\dim(X+Y)+\dim(X\cap Y)=\dim X+\dim Y$ for $X=A\cap B$, $Y=B\cap C$, and $\dist AB=0$ forces
$\dim(A\cap B)=\dim A=\dim B$; (d) and (e) follow from
the fact that each $U_j$ preserves inner products, together with (a) and (b).
\end{proof}

The gap can be tested on the orthogonal complement of the commutant, and for matrices it is the
inequality \eqref{eq:gap} of the introduction.

\begin{lemma}\label{lem:gap}
Let $V$ be an inner product space, $h\in\N$ and $U=(U_1,\dots,U_h)$ a tuple of unitaries of $V$.
\begin{enumerate}[label=(\alph*)]
\item Let $h>0$ and $\kappa\in\R$ with $\kappa\ge0$. Then $U$ has spectral gap $\kappa$ if and only
if every $T\in\End(V)$ with $\hsi XT=0$ for every $X\in\End(V)$ commuting with $U$ satisfies
\[
\kappa h\hsq T\le\sum_j\hsq{\cmt{U_j}T}.
\]
\item Let $h>0$ and $\alpha\in\R$, and assume that every $T\in\End(V)$ with $T\ne0$ and $\hsi XT=0$
for every $X\in\End(V)$ commuting with $U$ has a $j$ with
\[
\alpha^2\hsq T\le\hsq{U_jTU_j^{-1}-T}.
\]
Then $U$ has spectral gap $\alpha^2/h$.
\item Let $N\in\N$, let $U=(U_1,\dots,U_h)$ be a tuple of matrices in $\Un N$, regarded as unitaries
of $\Vz$ with its standard Hermitian inner product (\cref{def:notation}), and let $\kappa\in\R$. Then
every $T\in\Mat N$ has a $Z\in\Mat N$ with $U_jZ=ZU_j$ for every $j$ and \eqref{eq:gap} if and only
if $U$ has spectral gap $\kappa$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $U$ has spectral gap $\kappa$ and $T$ is orthogonal to every $X$ commuting with $U$, take $Z$
as in \cref{def:notation}; then $\hsi TZ=0$ and $\hsq{T-Z}=\hsq T+\hsq Z\ge\hsq T$
(\cref{lem:standard}(a)), and $\kappa\ge0$ gives the inequality after multiplication by $h$.
Conversely, for $T\in\End(V)$ let $Z$ be its commutant projection (\cref{lem:standard}(e)). Then
$T-Z$ is orthogonal to every $X$ commuting with $U$, and $\cmt{U_j}{T-Z}=\cmt{U_j}T$ because
$U_jZ=ZU_j$; the hypothesis for $T-Z$, divided by $h$, is the inequality of the spectral gap.

(b) Apply (a) with $\kappa=\alpha^2/h\ge0$, for which $\kappa h=\alpha^2$. For $T=0$ the left side is
$0$ and the right side is a sum of nonnegative terms. Otherwise take $j$ as in the hypothesis; since
$U_jTU_j^{-1}-T=\cmt{U_j}T\,U_j^{-1}$ and $U_j^{-1}$ is unitary,
$\alpha^2\hsq T\le\hsq{\cmt{U_j}T}\le\sum_{j'}\hsq{\cmt{U_{j'}}T}$ by \cref{lem:standard}(a).

(c) Every linear map of $\Vz$ is a unique matrix, a matrix commutes with every $U_j$ as a matrix
if and only if it commutes with $U$ as a linear map, the commutator of the linear maps of $U_j$ and
$M$ is the linear map of $U_jM-MU_j$, and $\hsq M=\fro M$ for $M\in\Mat N$, by
\cref{lem:standard}(a) in the standard basis of $\Vz$, whose $b$-th vector $M$ maps to the $b$-th
column of $M$. Hence \eqref{eq:gap} for $T$ and $Z$ is the inequality of the spectral gap for their
linear maps, and both implications follow.
\end{proof}

The distance of subspaces controls the Hilbert--Schmidt distance of their orthogonal projections,
and through it the commutators with the $U_j$.

\begin{lemma}\label{lem:proj-compare}
Let $V$ be an inner product space.
\begin{enumerate}[label=(\alph*)]
\item For all subspaces $A,B\le V$,
\[
\hsi{\Pj A}{\Pj B}=\hsq{\Pj A\Pj B},\qquad \hsq{\Pj A-\Pj B}\le\dist AB .
\]
\item For every unitary $u$ of $V$, every subspace $K\le V$ and every $v\in V$,
\[
\Pj{uK}v=u\Pj K(u^{-1}v),\qquad \hsq{\cmt u{\Pj K}}\le\dist K{uK}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We use that an orthogonal projection $P=\Pj K$ satisfies $Pv\in K$, $Pv=v$ for $v\in K$, $PP=P$,
$\adj P=P$ and $\hsq P=\dim K$ (write $\nrm{Pe^V_i}^2=\sum_k\abs{\ip{f_k}{e^V_i}}^2$ for an orthonormal basis $(f_k)$ of $K$ and sum
over $i$), and that
$\hsq{TP}\le\hsq T$ for every $T\in\End(V)$ (\cref{lem:standard}(a), as $\nrm{\adj Pv}\le\nrm v$).

(a) By \cref{lem:standard}(a), $\hsi{\Pj A}{\Pj B}=\tr(\Pj A\Pj B)=\tr(\Pj B\Pj A\Pj B)
=\hsi{\Pj A\Pj B}{\Pj A\Pj B}=\hsq{\Pj A\Pj B}$, by cyclicity of the trace, $\Pj B\Pj B=\Pj B$
and $\adj{\Pj A}\Pj A=\Pj A$. For $L=A\cap B$ every $\Pj Lv$ lies in $A$ and in $B$, so
$\Pj A\Pj B\Pj L=\Pj L$ and $\dim L=\hsq{\Pj L}=\hsq{(\Pj A\Pj B)\Pj L}\le\hsq{\Pj A\Pj B}$. Hence
\[
\hsq{\Pj A-\Pj B}=\dim A+\dim B-2\Re\hsi{\Pj A}{\Pj B}=\dim A+\dim B-2\hsq{\Pj A\Pj B}\le\dist AB .
\]

(b) The vector $x=u\Pj K(u^{-1}v)$ lies in $uK$, and $v-x=u\bigl(u^{-1}v-\Pj K(u^{-1}v)\bigr)$ is
orthogonal to $uK$ because $u$ preserves inner products; so $x=\Pj{uK}v$. Consequently
$\cmt u{\Pj K}u^{-1}=\Pj{uK}-\Pj K$, and since $u^{-1}$ is unitary, \cref{lem:standard}(a), part (a)
and the symmetry of $d$ give $\hsq{\cmt u{\Pj K}}=\hsq{\Pj{uK}-\Pj K}\le\dist K{uK}$.
\end{proof}

Under the gap, the defect of $K$ bounds $\hsq{\Pj K-Z}$, the squared Hilbert--Schmidt distance of
$\Pj K$ from the commutant; for $N>0$ this equals $w(N-w)/N-\hsq S$, where $S$ is the deviation of
the commutant projection from the multiple $(w/N)\Id$ of the identity. Thus \eqref{eq:loss} bounds
the defect from below by $\kappa h\,w(N-w)/N$ up to the term $\kappa h\hsq S$, which the balancing
of \cref{sec:gram} makes small.

\begin{proposition}\label{prop:exact-loss}
Let $V$ be an inner product space, $N=\dim V$, $h\in\N$, $U$ a tuple of $h$ unitaries of $V$, $K\le V$
a subspace, $w=\dim K$, and $Z$ a commutant projection of $\Pj K$ for $U$.
\begin{enumerate}[label=(\alph*)]
\item If $h>0$ and $\kappa$ is a real number with $\kappa>0$ such that $U$ has spectral gap $\kappa$, then
\begin{equation}\label{eq:loss}
\kappa h\,\hsq{\Pj K-Z}\le\dfc UK .
\end{equation}
\item If $N>0$, let $S=Z-(w/N)\Id$. Then
\begin{equation}\label{eq:deviation}
\hsq{\Pj K-Z}=\frac{w(N-w)}N-\hsq S,\quad \hsq S\le w,\quad \tr S=0,\quad \hsi S{\Pj K}=\hsq S,\quad
\adj S=S,
\end{equation}
and $S$ commutes with $U$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $P=\Pj K$.

(a) The gap gives a $Z'$ commuting with $U$ with $\kappa h\hsq{P-Z'}\le\sum_j\hsq{\cmt{U_j}P}$, and
$\sum_j\hsq{\cmt{U_j}P}\le\dfc UK$ by \cref{lem:proj-compare}(b). As $\hsq{P-Z}\le\hsq{P-Z'}$
(\cref{lem:standard}(e)) and $\kappa h>0$, \eqref{eq:loss} follows.

(b) Put $c=w/N$, so that $Z=S+c\Id$; $S$ commutes with $U$ by \cref{lem:standard}(e). We use the
orthogonality $\hsi X{P-Z}=0$ for $X=\Id$, $Z$ and $S$, together with \cref{lem:standard}(a). For
$X=\Id$: $\tr Z=\tr P=\hsq P=w$, as $P=\adj PP$, and $\tr\Id=\hsq{\Id}=N$, so $\tr S=w-cN=0$ and
$\hsi S{\Id}=\overline{\tr S}=0$. For $X=Z$: $\hsi PZ=\hsq Z$ is real, so
$\hsq{P-Z}=\hsq P+\hsq Z-2\Re\hsi PZ=w-\hsq Z$, and $\hsq Z=\hsq S+c^2N$ since $\hsi S{\Id}=0$. Hence
$\hsq{P-Z}=w-w^2/N-\hsq S$, and $\hsq{P-Z}\ge0$ gives $\hsq S\le w(N-w)/N\le w$. For $X=S$:
$\hsi SP=\hsi SZ=\hsq S+c\,\hsi S{\Id}=\hsq S$. Finally $\adj P=P$, so $\adj Z=Z$
(\cref{lem:standard}(e)) and $\adj S=S$ because $c$ is real.
\end{proof}

%% file: sections/gram.tex
This section proves the expansion estimate for semistable subspaces, \cref{prop:expansion}. By
\cref{prop:exact-loss}, the loss in \eqref{eq:loss} is the term $\kappa h\hsq S$, where $S$ is the
deviation of the commutant projection of $\Pj K$ from $(w/N)\Id$, and a commuting automorphism $g$
changes $K=gW$ without changing the defect. Balancing moves $W$ along this orbit until $\hsq S$ is
small. Its potential is a normalised logarithm of Gram determinants along the orbit. For semistable
$W$ the potential is bounded below on the whole orbit (\cref{prop:gram-lower}), and one commuting
change of scale lowers it by an amount proportional to $\hsq S$ (\cref{prop:descent}).

Throughout, for $N,m\in\N$ a matrix $M\in\C^{N\times m}$ has rows indexed by $\nset N$ and columns
indexed by $\nset m$; its rank is the dimension of the image of $x\mapsto Mx$, and $M_i\in\C^m$ is
its row $i$. For $T\subseteq\nset N$ with $\card T=m$ let $t_T\colon\nset m\to T$ be the increasing
enumeration of $T$ and $M_T\in\Mat m$ the matrix $(M_T)_{ka}=M_{t_T(k),a}$ of the rows in $T$.

\subsection{Gram determinants and weighted minors}\label{sec:gram-det}

Let $E$ be an inner product space and $N,m\in\N$. The \emph{Gram matrix} of a family
$v=(v_a)_{a\in\nset m}$ in $E$ is $\Gm v\in\Mat m$, $\Gm v_{ab}=\ip{v_a}{v_b}$, and its \emph{Gram
determinant} is the real number $\gd v=\Re\det\Gm v$. The \emph{coordinate matrix} of families
$\phi=(\phi_i)_{i\in\nset N}$ and $v$ is $M(\phi,v)\in\C^{N\times m}$,
$M(\phi,v)_{ia}=\ip{\phi_i}{v_a}$. For $M\in\C^{N\times m}$ and $T\subseteq\nset N$ the \emph{minor
weight} is $\mw TM=\abs{\det M_T}^2$ if $\card T=m$ and $\mw TM=0$ otherwise, and for
$d\colon\nset N\to\R$ the \emph{weighted minor sum} is
\[
\Sigma(M,d)=\sum_{T\subseteq\nset N,\ \card T=m}\Bigl(\prod_{i\in T}d_i\Bigr)\abs{\det M_T}^2 .
\]
Here $\diag(d)\in\Mat N$ is the diagonal matrix with entries $d_i$, regarded as complex numbers.

\begin{lemma}\label{lem:weighted-minors}
Let $E$ be an inner product space, $N,m\in\N$, $M\in\C^{N\times m}$ and $d\colon\nset N\to\R$.
\begin{enumerate}[label=(\alph*)]
\item In $\C$,
\begin{equation}\label{eq:cauchy-binet}
\det\bigl(\adj M\diag(d)M\bigr)=\Sigma(M,d).
\end{equation}
\item $\Sigma(M,d)=\sum_{T\subseteq\nset N}\bigl(\prod_{i\in T}d_i\bigr)\mw TM$, and $\mw TM\ge0$
for every $T\subseteq\nset N$.
\item If $m=N$, then $\det\bigl(\adj M\diag(d)M\bigr)=\bigl(\prod_{i\in\nset N}d_i\bigr)\abs{\det M}^2$.
\item Let $\phi=(\phi_i)_{i\in\nset N}$, $v=(v_a)_{a\in\nset m}$ and $u=(u_a)_{a\in\nset m}$ be
families in $E$ such that
\[
\ip{v_a}{v_b}=\sum_{i\in\nset N}d_i\,\overline{\ip{\phi_i}{u_a}}\,\ip{\phi_i}{u_b}
\qquad\text{for all }a,b\in\nset m .
\]
Then $\Gm v=\adj{M(\phi,u)}\diag(d)M(\phi,u)$ and $\gd v=\Sigma(M(\phi,u),d)$; if moreover
$m=N$, then $\gd v=\bigl(\prod_{i\in\nset N}d_i\bigr)\abs{\det M(\phi,u)}^2$.
\item If $\phi=(\phi_i)_{i\in\nset N}$ is an orthonormal basis of $E$, then
$\ip xy=\sum_{i\in\nset N}\overline{\ip{\phi_i}x}\,\ip{\phi_i}y$ for all $x,y\in E$, and
$\gd v=\Sigma(M(\phi,v),1)$ for every family $v=(v_a)_{a\in\nset m}$ in $E$, where $1$ is the
constant function with value $1$.
\item Let $v=(v_a)_{a\in\nset m}$ be a family in $E$ and $A\in\Mat m$, and let $vA$ be the family
$(vA)_a=\sum_{b\in\nset m}A_{ba}v_b$. Then $\Gm{vA}=\adj A\,\Gm v\,A$ and
$\gd{vA}=\abs{\det A}^2\gd v$. If $v$ is orthonormal, then $\Gm v=\Id$ and $\gd v=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the Cauchy--Binet formula $\det(XY)=\sum_{\card T=m}\det X^T\det Y_T$, where $X^T$ consists of
the columns of $X$ with indices in $T$ in increasing order, applied to $X=\adj M$ and
$Y=\diag(d)M$: one has $(\adj M)^T=\adj{(M_T)}$, $(\diag(d)M)_T=\diag(d\circ t_T)M_T$ and
$\det\adj A=\overline{\det A}$, so the term of $T$ is $(\prod_{i\in T}d_i)\abs{\det M_T}^2$. Part (b)
is the definition of $\mw TM$, and (c) is the multiplicativity of the determinant. In (d) the entry
$(a,b)$ of $\adj{M(\phi,u)}\diag(d)M(\phi,u)$ is the right side of the hypothesis, and (a), (c) give
the determinants. In (e) Parseval's identity is the hypothesis of (d) with $d=1$ and $u=v$. In (f)
the inner product, conjugate linear in the first slot, gives
$\ip{(vA)_a}{(vA)_c}=\sum_{b,b'}\overline{A_{ba}}\ip{v_b}{v_{b'}}A_{b'c}$, and the determinant is
multiplicative; an orthonormal family has Gram matrix $\Id$.
\end{proof}

\subsection{The capacity bound along commuting changes of coordinates}\label{sec:gram-lower}

For a linear map $g\colon E\to E$ and a family $v=(v_a)_{a\in\nset m}$ we write $gv=(gv_a)_{a\in\nset m}$.
Let $E$ be an inner product space, $h\in\N$, $U=(U_1,\dots,U_h)$ a tuple of unitaries of $E$ and
$N,w\in\N$. For a finite set $B\subseteq\N$, a set $T\subseteq\nset N$ is \emph{admissible} for $B$ if
$\card T=w$ and $wn\le N\card{\{i\in T:i<n\}}$ for every $n\in B$; $\Fr B$ is the set of orthonormal
families $\Phi=(\Phi_i)_{i\in\nset N}$ in $E$ with
\[
\ip{\Phi_k}{U_j\Phi_i}=0\quad\text{and}\quad\ip{\Phi_i}{U_j\Phi_k}=0
\qquad\text{for all }n\in B,\ i,k\in\nset N\text{ with }i<n\le k,\text{ and every }j;
\]
and for families $c=(c_a)_{a\in\nset w}$ and $\Phi=(\Phi_i)_{i\in\nset N}$ in $E$ the
\emph{admissible minor sum} is
$\Sigma_B(c,\Phi)=\sum_{T\text{ admissible for }B}\mw T{M(\Phi,c)}$.

\begin{proposition}[Capacity bound]\label{prop:gram-lower}
Let $E$ be an inner product space, $N=\dim E$, $h\in\N$ and $U=(U_1,\dots,U_h)$ a tuple of unitaries
of $E$. Let $W\le E$ be a subspace, $w\in\N$ and $c=(c_a)_{a\in\nset w}$ an orthonormal family with
$c_a\in W$ for every $a$, and suppose that $N\dim(W\cap Y)\le w\dim Y$ in $\N$ for every subspace
$Y\le E$ invariant under $U$.
\begin{enumerate}[label=(\alph*)]
\item There is a real number $m>0$ such that
\begin{equation}\label{eq:admissible-mass}
m\le\Sigma_B(c,\Phi)\qquad\text{for every }B\subseteq\{0,1,\dots,N\}\text{ and every }\Phi\in\Fr B.
\end{equation}
\item Suppose $N>0$ and let $e=(e_i)_{i\in\nset N}$ be an orthonormal basis of $E$. Then there is a
real number $m>0$ such that every linear automorphism $g$ of $E$ with $U_j(gv)=g(U_jv)$ for every $j$
and every $v\in E$ satisfies $\gd{ge}>0$, $\gd{gc}>0$ and
\begin{equation}\label{eq:gram-lower}
\log m+\frac wN\log\gd{ge}\le\log\gd{gc}.
\end{equation}
\end{enumerate}
\end{proposition}

For $g$ as in (b) we write $\Lf g=\log\gd{gc}-\frac wN\log\gd{ge}$, so that \eqref{eq:gram-lower}
reads $\Lf g\ge\log m$.

The idea is as follows. For a commuting automorphism $g$ the operator $\adj gg$ is self-adjoint,
positive and commutes with $U$, so in an orthonormal eigenbasis $\phi$ ordered by decreasing
eigenvalues, eigenvectors for different eigenvalues are not connected by any $U_j$: at every place
$n$ where the eigenvalues drop, $\ip{\phi_k}{U_j\phi_i}=0=\ip{\phi_i}{U_j\phi_k}$ for $i<n\le k$,
that is, $\phi\in\Fr B$ for the set $B$ of these places, and the span $L_n$ of the $\phi_k$ with
$k\ge n$ is invariant. By \cref{lem:weighted-minors}, $\gd{gc}$ is the sum over
$T$ of $(\prod_{i\in T}\sigma_i)\mw T{M(\phi,c)}$, and $\gd{ge}=\prod_i\sigma_i$. Semistability,
tested on the invariant spaces $L_n$, bounds $\dim(W\cap L_n)$ by $w(N-n)/N$, so the first $n$ rows of
$M(\phi,c)$ have rank at least $wn/N$, and the greedy choice of pivot rows yields a nonvanishing
maximal minor whose row set $T$ has at least $wn/N$ elements below every drop. For such $T$, summation
by parts gives $\prod_{i\in T}\sigma_i\ge(\prod_i\sigma_i)^{w/N}$, since the larger eigenvalues come
first. The eigenbasis depends on $g$, but it lies in one of finitely many compact sets $\Fr B$ on which
the admissible minor sum is continuous and positive; this gives the uniform constant $m$.

\begin{proof}
(a) Fix $B\subseteq\{0,\dots,N\}$ and $\Phi\in\Fr B$, and put $M=M(\Phi,c)$. The orthonormal family
$\Phi$ has $N=\dim E$ members, so it is an orthonormal basis of $E$. For $n\le N$ let $L_n$ be the
subspace of vectors $v$ with $\ip{\Phi_k}v=0$ for all $k<n$; it meets the span of the $n$ vectors
$\Phi_k$, $k<n$, only in $0$, so $\dim L_n\le N-n$. For $n\in B$ the subspace $L_n$ is invariant under
$U$: for $v\in L_n$ and $k<n$, $\ip{\Phi_k}{U_jv}=\sum_i\ip{\Phi_i}v\ip{\Phi_k}{U_j\Phi_i}$, and the
term of $i$ vanishes for $i<n$ because $v\in L_n$ and for $i\ge n$ because $\Phi\in\Fr B$.

Let $f(x)=\sum_ax_ac_a$ for $x\in\C^w$. Then $(Mx)_k=\ip{\Phi_k}{f(x)}$, so $Mx=0$ implies $f(x)=0$, as
all coordinates of $f(x)$ in the basis $\Phi$ vanish, and then $x=0$ since $c$ is orthonormal. Hence
$\rank M=w$. Let $P$ be the set of pivot rows, the $i\in\nset N$ such that $M_i$ does not lie in the
span of the rows $M_k$, $k<i$. By induction on $n$, the span of the rows $M_k$ with $k<n$ equals the
span of the pivot rows below $n$, and its dimension is $\card{\{i\in P:i<n\}}$: for $n<N$, passing from $n$
to $n+1$ adds the row $M_n$, which raises the dimension by one exactly when $n\in P$. For $n=N$ this
gives $\card P=\rank M=w$ and the linear independence of the rows indexed by $P$, so
$\mw PM=\abs{\det M_P}^2>0$.

Let $n\in B$ and let $M_{<n}$ be the matrix of the rows $M_k$, $k<n$. By the previous paragraph and
rank--nullity, $\card{\{i\in P:i<n\}}+\dim\ker M_{<n}=w$. The injective map $f$ sends $\ker M_{<n}$
into $W\cap L_n$, and $L_n$ is invariant, so the hypothesis gives
\[
N\dim\ker M_{<n}\le N\dim(W\cap L_n)\le w\dim L_n\le w(N-n).
\]
Hence $wn\le N\card{\{i\in P:i<n\}}$, and $P$ is admissible for $B$. All terms of $\Sigma_B(c,\Phi)$
are nonnegative by \cref{lem:weighted-minors}(b), so $\Sigma_B(c,\Phi)\ge\mw PM>0$.

The set $\Fr B$ is closed and bounded in the finite-dimensional space $E^N$, being defined by
equations between continuous functions of $\Phi$ and consisting of families of unit vectors; hence it
is compact. The function $\Phi\mapsto\Sigma_B(c,\Phi)$ is continuous, each $\mw T{M(\Phi,c)}$ being
$0$ or the squared modulus of a determinant of the entries $\ip{\Phi_{t_T(k)}}{c_a}$. If $\Fr B$ is
nonempty, the function attains on $\Fr B$ a minimum $m_B$, which is positive by the preceding
paragraphs; otherwise put $m_B=1$. The minimum $m$ of the finitely many $m_B$,
$B\subseteq\{0,\dots,N\}$, satisfies \eqref{eq:admissible-mass}.

(b) Let $m>0$ be the number of (a); it does not depend on $g$. Let $g$ be a linear automorphism of
$E$ commuting with every $U_j$, and put $H=\adj gg$. Then $\ip{gx}{gy}=\ip x{Hy}$ for all $x,y$, $H$
is self-adjoint, and $H$ commutes with $U$, since the commutant is closed under adjoints and
products (\cref{lem:standard}(e)). By the spectral theorem there are an orthonormal basis
$\phi=(\phi_i)_{i\in\nset N}$ of $E$ and real numbers $\sigma_i$ with $H\phi_i=\sigma_i\phi_i$, which
after a permutation of the indices we take antitone in $i$; each $\sigma_i=\nrm{g\phi_i}^2$ is positive
because $g$ is injective.

Let $B=\{n+1:n\in\N,\ n+1<N,\ \sigma_{n+1}\ne\sigma_n\}\subseteq\{0,\dots,N\}$. Then $\phi\in\Fr B$. Indeed,
if $H'$ is self-adjoint and commutes with $u$, and $H'\phi'=\mu\phi'$, $H'\chi=\nu\chi$ with real
$\mu\ne\nu$, then $\mu\ip{\phi'}{u\chi}=\ip{H'\phi'}{u\chi}=\ip{\phi'}{uH'\chi}=\nu\ip{\phi'}{u\chi}$, so
$\ip{\phi'}{u\chi}=0$; and for $n\in B$ and $i<n\le k$ the antitone sequence gives
$\sigma_k\le\sigma_n<\sigma_{n-1}\le\sigma_i$. This applies with $H'=H$ and $u=U_j$ to the pairs
$(\phi_k,\phi_i)$ and $(\phi_i,\phi_k)$.

Since $\ip{gx}{gy}=\ip x{Hy}=\sum_i\sigma_i\overline{\ip{\phi_i}x}\,\ip{\phi_i}y$ by Parseval's
identity, \cref{lem:weighted-minors}(d) with $d=\sigma$ gives $\gd{gc}=\Sigma(M(\phi,c),\sigma)$ and
$\gd{ge}=(\prod_i\sigma_i)\abs{\det M(\phi,e)}^2$, and with $d=1$, together with
\cref{lem:weighted-minors}(f), $1=\gd e=\abs{\det M(\phi,e)}^2$. Hence $\gd{ge}=\prod_i\sigma_i>0$.

We use summation by parts in the following form. Let $x\colon\nset N\to\R$ be antitone and
$T\subseteq\nset N$ with $\card T=w$ such that
\[
w(n+1)\le N\,\card{\{i\in T:i<n+1\}}\qquad\text{for every }n\in\N\text{ with }n+1<N\text{ and }x_{n+1}\ne x_n .
\]
Then $w\sum_{i\in\nset N}x_i\le N\sum_{i\in T}x_i$. For $N=0$ the assertion is immediate. Suppose
$N\ge1$ and put $G_k=\sum_{j<k}y_j$, where $y_j=N-w$ for $j\in T$ and $y_j=-w$ otherwise, so that
$G_k=N\card{\{i\in T:i<k\}}-wk$ and $G_N=0$. Then
\[
\sum_{i<N}x_iy_i=x_{N-1}G_N+\sum_{i+1<N}(x_i-x_{i+1})G_{i+1}=\sum_{i+1<N}(x_i-x_{i+1})G_{i+1},
\]
and every term is nonnegative: it vanishes if $x_{i+1}=x_i$, and otherwise $x_i-x_{i+1}\ge0$ and
$G_{i+1}\ge0$ by the hypothesis. Since $\sum_ix_iy_i=N\sum_{i\in T}x_i-w\sum_ix_i$, the assertion
follows.

Let $T$ be admissible for $B$ and apply this to the antitone sequence $x_i=\log\sigma_i$: where
$\log\sigma_{n+1}\ne\log\sigma_n$ one has $n+1\in B$, and admissibility gives the displayed
hypothesis. Dividing by $N>0$, $\beta=\exp\bigl(\frac wN\sum_i\log\sigma_i\bigr)\le\prod_{i\in T}\sigma_i$.
By (a) and $\phi\in\Fr B$, and since the terms of the sets $T$ that are not admissible are
nonnegative,
\[
\beta m\le\beta\,\Sigma_B(c,\phi)\le\sum_{T\subseteq\nset N}\Bigl(\prod_{i\in T}\sigma_i\Bigr)\mw T{M(\phi,c)}
=\Sigma(M(\phi,c),\sigma)=\gd{gc}
\]
by \cref{lem:weighted-minors}(b). Hence $\gd{gc}>0$, and taking logarithms,
$\log m+\frac wN\log\gd{ge}\le\log\gd{gc}$, as $\sum_i\log\sigma_i=\log\gd{ge}$.
\end{proof}

%% file: sections/descent.tex
\subsection{A quantitative change of scale}\label{sec:scale}

The balancing step is one change of scale in the eigenbasis of the deviation of
\cref{prop:exact-loss}: it lies in the commutant, preserves the Gram determinant of every basis of
$V$, and lowers that of every family of $\dim K$ vectors in a given subspace $K$ by a definite factor.

\begin{proposition}[Commuting descent]\label{prop:descent}
Let $V$ be an inner product space, $N=\dim V$, $h\in\N$ and $U=(U_1,\dots,U_h)$ a tuple of unitaries of
$V$. Let $S\in\End(V)$ be self-adjoint, that is $\ip{Sx}y=\ip x{Sy}$ for all $x,y\in V$, and commute
with $U$. Let $K\le V$ be a subspace with $w=\dim K\ge1$, and assume
\[
\tr S=\hsi{\Id}S=0,\qquad\hsi S{\Pj K}=\hsq S,\qquad\hsq S\le w .
\]
Then there is an invertible linear map $E\colon V\to V$ that commutes with $U$ such that
\begin{equation}\label{eq:descent}
\begin{aligned}
\gd{Eu}&=\gd u&&\text{for every }u\colon\nset N\to V,\\
\gd{Ec}&\le\Bigl(1-\frac{\hsq S}{4w}\Bigr)\gd c&&\text{for every }c\colon\nset w\to V\text{ with }c_a\in K\text{ for all }a .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Let $\psi$ be an orthonormal eigenbasis of $S$ with $S\psi_k=\nu_k\psi_k$, put $t=1/(4w)$ and
$s=\hsq S$, and let $E=e^{-tS}$ be the operator of the functional calculus of $S$ that multiplies
$\psi_k$ by $e^{-t\nu_k}$; it is invertible, it commutes with $U$ because each $U_j$ maps every
eigenspace of $S$ to itself, and $\gd{Eu}=e^{-2t\sum_k\nu_k}\gd u=\gd u$ by
\cref{lem:weighted-minors}(d), since $\sum_k\nu_k=\tr S=0$.
By \cref{lem:weighted-minors}(f) it suffices to prove $\gd{Eo}\le1-ts$ for an orthonormal basis
$o=(o_a)_{a\in\nset w}$ of $K$, and \cref{lem:weighted-minors}(d) gives
$\gd{Eo}=\sum_Te^{-2ta_T}\mw TM$ with $M=M(\psi,o)$ and $a_T=\sum_{k\in T}\nu_k$; for $\card T=w$
the Cauchy--Schwarz inequality and $\sum_k\nu_k^2=s\le w$ give $a_T^2\le ws\le w^2$, so
$\abs{2ta_T}\le1/2$, and $e^x\le1+x+x^2$ for $\abs x\le1$ bounds the term of $T$ by
$(1-2ta_T+4t^2ws)\mw TM$.
The marginal weights $\sum_T\mw TM=1$ and $\sum_{T\ni k}\mw TM=\sum_a\abs{\ip{\psi_k}{o_a}}^2$, the
second from \eqref{eq:cauchy-binet} for the weight $d$ that vanishes at $k$ and equals $1$ elsewhere,
for which $\adj M\diag(d)M$ is the identity minus a perturbation of rank at most one, turn
$\hsi S{\Pj K}=\sum_k\nu_k\sum_a\abs{\ip{\psi_k}{o_a}}^2=s$ into $\sum_Ta_T\mw TM=s$, so
$\gd{Eo}\le1+4t^2ws-2ts\le1-ts$, since $4tw\le1$.
\end{proof}

\subsection{Balancing and expansion for semistable subspaces}\label{sec:expansion}

The capacity bound and the descent are played against each other along the orbit $gW$ of a
semistable subspace under commuting automorphisms $g$. These leave the defect unchanged. If the
deviation $S$ of $gW$ in \cref{prop:exact-loss} has $\hsq S=s$, composing $g$ with the map $E$ of \cref{prop:descent} for $K=gW$ keeps
$\gd{ge}$ and lowers $\gd{gc}$ by the factor $1-s/(4w)$, so it lowers $\Lf g$ by at least
$s/(4w)$; by \cref{prop:gram-lower}(b), $\Lf g$ cannot decrease without bound. Hence the orbit
contains subspaces of arbitrarily small deviation, and on these \eqref{eq:loss} with
\eqref{eq:deviation} gives the full bound. The argument uses only the infimum of $\Lf g$ over the
orbit; it does not need a subspace of deviation zero in the orbit. In the theory of quiver
representations, King shows that a point of the space of representations of a quiver is semistable
in the sense of geometric invariant theory for the character $\chi_\theta$ attached to a weight
$\theta$ if and only if the
representation $M$ satisfies $\theta(M)=0$ and $\theta(M')\ge0$ for every subrepresentation $M'$
\cite[Definition~1.1 and Proposition~3.1]{King1994}, and Iwamasa, Oki and Soma show that this semistability of a representation
of an acyclic quiver is equivalent to the approximate scalability of an associated completely positive
map to marginals determined by a weight \cite[Section~1.2 and Lemma~3.2]{IwamasaOkiSoma2025}.

\begin{proposition}[Expansion for semistable subspaces]\label{prop:expansion}
Let $V$ be an inner product space, $N=\dim V$, $h\in\N$ with $h>0$, $\kappa\in\R$ with $\kappa>0$,
and $U$ a tuple of $h$ unitaries of $V$ with spectral gap $\kappa$. Let $W\le V$ be a subspace that is
semistable for $U$, that is $N\dim(W\cap Y)\le\dim W\dim Y$ in $\N$ for every subspace $Y\le V$
invariant under $U$. Then
\[
\kappa h\dim W\,(N-\dim W)\le N\,\dfc UW .
\]
\end{proposition}

\begin{proof}
Put $w=\dim W$. By \cref{lem:standard}(c), $\dfc UW\ge0$, so the assertion holds if $w=0$ or $w=N$.
Assume $1\le w<N$. Let $c=(c_a)_{a\in\nset w}$ be an orthonormal basis of $W$ and
$e=(e_i)_{i\in\nset N}$ one of $V$, and let $m>0$ be given by \cref{prop:gram-lower}(b) for $W$, $c$ and
$e$, whose semistability hypothesis is that of $W$. Call a linear automorphism of $V$ commuting with
$U$ a commuting automorphism; for such $g$ the subspace $gW$ has dimension $w$ and
$\dfc U{gW}=\dfc UW$ (\cref{lem:standard}(c)).

Let $g$ be a commuting automorphism, $K=gW$, $Z$ a commutant projection of $\Pj K$
(\cref{lem:standard}(e)), $S=Z-(w/N)\Id$ and $s=\hsq S$. Then
\begin{equation}\label{eq:loss-moved}
\kappa h\Bigl(\frac{w(N-w)}N-s\Bigr)\le\dfc UW,
\end{equation}
by \eqref{eq:loss}, the identity $\hsq{\Pj K-Z}=w(N-w)/N-s$ of \eqref{eq:deviation} and
$\dfc UK=\dfc UW$. Moreover there is a commuting automorphism $g'$ with
\begin{equation}\label{eq:L-decrease}
\Lf{g'}\le\Lf g-\frac{s}{4w}.
\end{equation}
Indeed, by \cref{prop:exact-loss}(b) the operator $S$ is self-adjoint, commutes with $U$ and satisfies
$\tr S=0$, $\hsi S{\Pj K}=s$ and $s\le w=\dim K$, so \cref{prop:descent} gives an invertible $E$
commuting with $U$ with \eqref{eq:descent}. Put $g'=Eg$, a commuting automorphism. By
\eqref{eq:descent}, $\gd{g'e}=\gd{ge}$, and, as $gc$ is a family of $w=\dim K$ vectors of $K$,
$\gd{g'c}\le r\gd{gc}$ with $r=1-s/(4w)$. Here $0\le s\le w$, so $r\ge3/4>0$; both Gram
determinants are positive by the choice of $m$, and $\log r\le r-1$ gives \eqref{eq:L-decrease}.

Next, for every $\varepsilon>0$ there are a commuting automorphism $g$ and a commutant projection $Z$
of $\Pj{gW}$ with $\hsq{Z-(w/N)\Id}<\varepsilon$. Otherwise, for some $\varepsilon>0$, iterating
\eqref{eq:L-decrease} from $g=\Id$ gives for every $k\in\N$ a commuting automorphism $g$ with
$\Lf g\le\Lf{\Id}-k\varepsilon/(4w)$, and for $k>4w(\Lf{\Id}-\log m)/\varepsilon$ this contradicts
$\Lf g\ge\log m$. For these $g$ and $Z$, \eqref{eq:loss-moved} and $\kappa h\ge0$ give
$\kappa h(w(N-w)/N-\varepsilon)\le\dfc UW$. Letting $\varepsilon\to0$ and multiplying by $N>0$ gives the
assertion.
\end{proof}

\section{Density filtration and invariant-subspace repair}\label{sec:filtration}

Arbitrary subspaces are reduced to semistable ones by an induction on invariant subspaces
(\cref{prop:induction}). Its splitting step decomposes a subspace $W$ along an invariant subspace $Y$
into $W\cap Y$ and the image $QW$ of $W$ under the orthogonal projection $Q$ onto the orthogonal
complement $Y^\perp$; the dimensions add as in \eqref{eq:layers}, and the defects of the two parts add
up to at most that of $W$, \eqref{eq:layer-defect}.

\begin{lemma}[Layers]\label{lem:layers}
Let $V$ be an inner product space, $Y,W\le V$ subspaces and $Q=\Pj{Y^\perp}$.
\begin{enumerate}[label=(\alph*)]
\item $Qv=0$ for every $v\in Y$, and $v-Qv\in Y$ for every $v\in V$.
\item $\dim W=\dim QW+\dim(W\cap Y)$.
\item If $R\le V$ is a subspace with $Y\subseteq R$ and $W\subseteq R$, then $QW\subseteq Y^\perp\cap R$.
\item For every subspace $X\le V$ with $X\subseteq Y^\perp$,
\begin{equation}\label{eq:layers}
\dim\bigl(W\cap(Y+X)\bigr)=\dim(W\cap Y)+\dim(QW\cap X),\qquad
\dim(Y+X)=\dim Y+\dim X .
\end{equation}
\item If $h\in\N$, $U=(U_1,\dots,U_h)$ is a tuple of unitaries of $V$ and $Y$ is invariant under $U$, then
\begin{equation}\label{eq:layer-defect}
\dfc U{W\cap Y}+\dfc U{QW}\le\dfc UW .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the characterisation of the orthogonal projection (\cref{def:notation}) together with
$(Y^\perp)^\perp=Y$. By (a) the kernel of $Q$ is $Y$, and rank--nullity for $Q$ restricted to $W$
gives (b). For (c), $Qw=w-(w-Qw)$ with $w\in R$ and $w-Qw\in Y\subseteq R$. For (d), apply (b) to
$W'=W\cap(Y+X)$: then $W'\cap Y=W\cap Y$, and $QW'=QW\cap X$, since $Q(y+x)=x$ for $y\in Y$, $x\in X$,
and conversely $w=(w-Qw)+Qw\in Y+X$ when $Qw\in X$; the second identity holds because $Y\cap X=0$.

(e) Fix $j$, write $u=U_j$ and $B=W\cap uW$. Then $B\cap Y\subseteq(W\cap Y)\cap u(W\cap Y)$, as
$u^{-1}$ maps $Y$ to itself, and $QB\subseteq QW\cap u(QW)$, as $Y^\perp$ is invariant and so $Q$
commutes with $u$ (\cref{lem:standard}(d)). With $\dist X{uX}=2\dim X-2\dim(X\cap uX)$
(\cref{lem:standard}(c)) and (b) for $W$ and for $B$,
\[
\dist W{uW}=2\dim QW+2\dim(W\cap Y)-2\dim QB-2\dim(B\cap Y)
\ge\dist{QW}{u(QW)}+\dist{W\cap Y}{u(W\cap Y)},
\]
and summation over $j$ gives \eqref{eq:layer-defect}.
\end{proof}

%% file: sections/repair.tex

The repair of an arbitrary subspace $W$ splits $W$ along an invariant subspace $Y_1$ in which the
density of $W$ is maximal. Inside $Y_1$ the part $W\cap Y_1$ is semistable for the tuple restricted
to $Y_1$, so \cref{prop:expansion} bounds its defect from below. The projection of $W$ to
$Y_1^\perp$ has, in every invariant subspace of $Y_1^\perp$, density at most that of $W\cap Y_1$ in
$Y_1$, so the same step can be repeated inside $Y_1^\perp$, and the defect splits along $Y_1$ by
\eqref{eq:layer-defect}. Each part is then replaced by $0$ or by its whole invariant subspace,
according as its density is at most or above one half, and the expansion bound pays for this
replacement with a factor two.

\begin{theorem}[Density filtration]\label{prop:induction}
Let $V$ be an inner product space, $h\in\N$, $U=(U_1,\dots,U_h)$ a tuple of unitaries of $V$, $n\in\N$
and $R\le V$ a subspace invariant under $U$ with $\dim R=n$. In (a), (b) and (d) assume moreover
$h>0$ and let $\kappa\in\R$ with $\kappa>0$ be such that $U$ has spectral gap $\kappa$.
\begin{enumerate}[label=(\alph*)]
\item Every subspace $W\le R$ such that $2\dim(W\cap Y)\le\dim Y$ for every subspace $Y\le V$
invariant under $U$ with $Y\le R$ satisfies $\kappa h\dim W\le2\dfc UW$.
\item For every subspace $W\le R$ there is a subspace $Y\le V$ invariant under $U$ with $Y\le R$ and
$\kappa h\,\dist WY\le2\dfc UW$.
\item If $R\ne0$, then for every subspace $W\le V$ there is a subspace $Y\le V$ invariant under $U$
with $Y\le R$ and $Y\ne0$ such that every subspace $Y'\le V$ invariant under $U$ with $Y'\le R$ and
$Y'\ne0$ satisfies
\[
\dim(W\cap Y')\,\dim Y\le\dim(W\cap Y)\,\dim Y' .
\]
\item Every subspace $W\le R$ such that $\dim R\,\dim(W\cap Y)\le\dim W\dim Y$ in $\N$ for every
subspace $Y\le V$ invariant under $U$ with $Y\le R$ satisfies
\[
\kappa h\dim W\,(\dim R-\dim W)\le\dim R\,\dfc UW .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(c) The pairs $(\dim(W\cap Y),\dim Y)$, for $Y\le R$ invariant with $Y\ne0$, form a finite subset of
$\{0,\dots,\dim V\}^2$, nonempty since it contains the pair of $R$. Let $Y$ realise a pair $(a,b)$ at
which $a/b$ is maximal; for $Y'$ as in (c) with pair $(a',b')$ we have $a'/b'\le a/b$, and
multiplying by $bb'>0$ gives the assertion.

(d) Since $R$ is invariant, the restrictions $\rst{U_j}R$ form a tuple $\rst UR$ of unitaries of the
inner product space $R$ (\cref{lem:standard}(d)). Let $i\colon R\to V$ be the inclusion and
$\pj R\colon V\to R$ the orthogonal projection regarded as a map into $R$; then $\pj RU_j=\rst{U_j}R\pj R$,
since $\Pj R$ commutes with $U$ (\cref{lem:standard}(d)). The tuple $\rst UR$ has spectral gap
$\kappa$. Indeed, for $T\in\End(R)$ the gap of $U$ gives $Z\in\End(V)$ commuting with $U$ with
$\kappa\hsq{iT\pj R-Z}\le h^{-1}\sum_j\hsq{\cmt{U_j}{iT\pj R}}$; the compression $\pj RZi$ commutes
with $\rst UR$; and $\cmt{U_j}{iT\pj R}=i\,\cmt{\rst{U_j}R}T\,\pj R$ and
$T-\pj RZi=\pj R(iT\pj R-Z)i$, where composition with $i$ on the left and $\pj R$ on the right does not
change the squared Hilbert--Schmidt norm and compression by $\pj R$ and $i$ does not increase it
(\cref{lem:standard}(a)). The subspaces of $R$ invariant under $\rst UR$ are the subspaces of $V$
invariant under $U$ and contained in $R$, and dimensions, intersections, distances and defects are
the same in $R$ as in $V$. So the hypothesis of (d) says that $W$ is semistable for $\rst UR$ in $R$,
and (d) is \cref{prop:expansion} for $R$, $\rst UR$ and $W$.

(a), (b) By strong induction on $n$, we assume both assertions for invariant subspaces of dimension
less than $n$. If $R=0$, then $W=0$, and (a) and (b), with $Y=0$, read $0\le2\dfc UW$, which holds
by \cref{lem:standard}(c). Let $R\ne0$ and choose $Y_1$ by (c). Put $W_1=W\cap Y_1$,
$W_2=\Pj{Y_1^\perp}W$, $R'=Y_1^\perp\cap R$, $r=\dim Y_1>0$ and $a=\dim W_1\le r$. The subspace $R'$ is
invariant (\cref{lem:standard}(d)), $\dim Y_1+\dim R'=\dim R$, so $\dim R'<n$, and $W_2\le R'$
(\cref{lem:layers}); the induction hypothesis applies to $R'$ and $W_2$, and we call its two
assertions (a$'$) and (b$'$). By \cref{lem:layers} and \eqref{eq:layer-defect},
\[
\dim W=\dim W_1+\dim W_2,\qquad \dfc U{W_1}+\dfc U{W_2}\le\dfc UW .
\]
For an invariant $H\le Y_1$ we have $W_1\cap H=W\cap H$, and the choice of $Y_1$ for $Y'=H$ (trivially
if $H=0$) gives $r\dim(W_1\cap H)\le a\dim H$. So (d), with $Y_1$ in place of $R$, applies to $W_1$:
\begin{equation}\label{eq:ratio-expansion}
\kappa h\,a\,(r-a)\le r\,\dfc U{W_1}.
\end{equation}
For an invariant $Y_2\le R'$ we have $Y_2\le Y_1^\perp$, so \eqref{eq:layers} gives
$\dim(W\cap(Y_1+Y_2))=a+\dim(W_2\cap Y_2)$ and $\dim(Y_1+Y_2)=r+\dim Y_2$, and the choice of $Y_1$
for $Y'=Y_1+Y_2$ gives
\begin{equation}\label{eq:ratio-pass}
\dim(W_2\cap Y_2)\,r\le a\dim Y_2 .
\end{equation}

Proof of (a). For $Y=Y_1$ the hypothesis gives $2a\le r$, so $r/2\le r-a$, and
\eqref{eq:ratio-expansion} gives $\kappa h\dim W_1\le2\dfc U{W_1}$. With $2a\le r$,
\eqref{eq:ratio-pass} gives $2\dim(W_2\cap Y_2)\le\dim Y_2$ for every invariant $Y_2\le R'$, so (a$'$)
gives $\kappa h\dim W_2\le2\dfc U{W_2}$. Adding the two bounds and using the splitting gives (a).

Proof of (b). If the hypothesis of (a) holds, $Y=0$ satisfies (b), since $\dist W0=\dim W$.
Otherwise there is an invariant $Y_0\le R$ with $\dim Y_0<2\dim(W\cap Y_0)$; then $\dim(W\cap Y_0)>0$
and $Y_0\ne0$. The choice of $Y_1$ gives $0<\dim(W\cap Y_0)\,r\le a\dim Y_0$, so $a>0$, and therefore
$a\dim Y_0<2a\dim(W\cap Y_0)$; dividing $\dim(W\cap Y_0)\,r<2a\dim(W\cap Y_0)$ by $\dim(W\cap Y_0)$
gives $r<2a$. By (b$'$) there is an invariant $Y_2\le R'$ with
$\kappa h\,\dist{W_2}{Y_2}\le2\dfc U{W_2}$. The subspace $Y_*=Y_1+Y_2\le R$ is invariant, and
\eqref{eq:layers} with $\dim W=a+\dim W_2$ gives
\[
\dist W{Y_*}=(r-a)+\dist{W_2}{Y_2} .
\]
As $r/2\le a$ and $r-a\ge0$, \eqref{eq:ratio-expansion} gives $\kappa h\,(r-a)\le2\dfc U{W_1}$. Adding
the bound for $Y_2$ and using the splitting gives $\kappa h\,\dist W{Y_*}\le2\dfc UW$.
\end{proof}

\section{Graphs, intertwiners and structured repair}\label{sec:graphs}

We show that the spectral gap passes to diagonal copies of the tuple, and we replace an invariant
subspace of $V\oplus V$ near the graph of $X$ by the graph of a commuting map.

\begin{lemma}[Doubling and diagonal copies]\label{lem:doubling}
Let $V$ be an inner product space, $h\in\N$, $U=(U_1,\dots,U_h)$ a tuple of unitaries of $V$, $A$ a
unitary of $V$ and $\kappa\in\R$. Let $V\oplus V$ be the inner product space of pairs
$x=(x_1,x_2)$ of elements of $V$ with $\ip xy=\ip{x_1}{y_1}+\ip{x_2}{y_2}$, let
$\pi_1x=x_1$, $\pi_2x=x_2$ be its coordinate maps and $i_1v=(v,0)$, $i_2v=(0,v)$ its inclusions, let
$A\oplus A$ be the unitary $(x_1,x_2)\mapsto(Ax_1,Ax_2)$ of $V\oplus V$, and let
$\Ut=(U_1\oplus U_1,\dots,U_h\oplus U_h)$ be the \emph{doubled tuple}. For $m\in\N$ let $V^m$ be the
inner product space of tuples $x=(x_1,\dots,x_m)$ of elements of $V$ with
$\ip xy=\sum_{a=1}^m\ip{x_a}{y_a}$, and let $U^{(m)}$ be the tuple of unitaries
$U^{(m)}_jx=(U_jx_1,\dots,U_jx_m)$ of $V^m$.
\begin{enumerate}[label=(\alph*)]
\item For $x,y\in V\oplus V$ and $v\in V$:
$\ip xy=\ip{\pi_1x}{\pi_1y}+\ip{\pi_2x}{\pi_2y}$ and $\nrm x^2=\nrm{\pi_1x}^2+\nrm{\pi_2x}^2$;
$\pi_1i_1v=v$, $\pi_1i_2v=0$, $\pi_2i_1v=0$, $\pi_2i_2v=v$; $i_1\pi_1x+i_2\pi_2x=x$; and if
$\pi_1x=\pi_1y$ and $\pi_2x=\pi_2y$ then $x=y$.
\item $\adj{i_1}=\pi_1$, $\adj{i_2}=\pi_2$, $\adj{\pi_1}=i_1$ and $\adj{\pi_2}=i_2$.
\item For every inner product space $E$ and every linear map $S\colon E\to V\oplus V$,
$\hsq S=\hsq{\pi_1S}+\hsq{\pi_2S}$; and for every $T\in\End(V\oplus V)$,
\[
\hsq T=\hsq{\pi_1Ti_1}+\hsq{\pi_1Ti_2}+\hsq{\pi_2Ti_1}+\hsq{\pi_2Ti_2}.
\]
\item For $x\in V\oplus V$ and $v\in V$: $\pi_a((A\oplus A)x)=A\pi_ax$ and
$(A\oplus A)i_av=i_aAv$ for $a=1,2$.
\item Let $T\in\End(V\oplus V)$, and let $P\colon V\oplus V\to V$ and $I\colon V\to V\oplus V$ be
linear maps with $P((A\oplus A)x)=A(Px)$ for every $x\in V\oplus V$ and $(A\oplus A)(Iv)=I(Av)$ for
every $v\in V$. Then $P\,\cmt{A\oplus A}T\,I=\cmt A{PTI}$.
\item If $U$ has spectral gap $\kappa$, then the doubled tuple $\Ut$ has spectral gap $\kappa$.
\item If $U$ has spectral gap $\kappa$, then $U^{(m)}$ has spectral gap $\kappa$ for every $m\in\N$.
\item Assume $h>0$, $\kappa>0$ and that $U$ has spectral gap $\kappa$, and let $N=\dim V$ and
$m\in\N$. Then $U^{(m)}$ has spectral gap $\kappa$; every subspace $W\le V^m$ has a subspace $Y\le V^m$
invariant under $U^{(m)}$ with $\kappa h\dist WY\le2\dfc{U^{(m)}}W$; every $X\in\End(V^m)$ has a
$Z\in\End(V^m)$ commuting with $U^{(m)}$ with
\[
\kappa h\rank(X-Z)\le4\sum_j\rank\cmt{U^{(m)}_j}X ;
\]
and every subspace $W\le V^m$ with $mN\dim(W\cap Y)\le\dim W\dim Y$ in $\N$ for every subspace
$Y\le V^m$ invariant under $U^{(m)}$ satisfies
\[
\kappa h\dim W\,(mN-\dim W)\le mN\,\dfc{U^{(m)}}W .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b), (d) A vector of $V\oplus V$ is the pair of its coordinates; the identities follow by
comparing coordinates, and (b) from $\ip x{i_av}=\ip{\pi_ax}v$.

(c) Computing $\hsq S$ in an orthonormal basis of $E$ and using (a) gives
$\hsq S=\hsq{\pi_1S}+\hsq{\pi_2S}$. Applied to $\adj{(\pi_aT)}$, with the invariance of the norm under
adjoints (\cref{lem:standard}(a)) and (b), it gives $\hsq{\pi_aT}=\hsq{\pi_aTi_1}+\hsq{\pi_aTi_2}$, and
the four-block formula follows.

(e) For $v\in V$,
$P\,\cmt{A\oplus A}T\,Iv=P((A\oplus A)TIv)-PT((A\oplus A)Iv)=A(PTIv)-PTI(Av)$.

(g) Let $\pi_a\colon V^m\to V$ and $i_a\colon V\to V^m$ be the coordinate maps and the inclusions.
As in (a) and (b), $\adj{i_a}=\pi_a$ and $\nrm x^2=\sum_a\nrm{\pi_ax}^2$. Summing this identity over an
orthonormal basis of the domain gives $\hsq S=\sum_a\hsq{\pi_aS}$ for every linear map $S$ into $V^m$,
and as in (c), $\hsq T=\sum_{a,b}\hsq{T_{ab}}$ for $T\in\End(V^m)$ and $T_{ab}=\pi_aTi_b$. Let $T\in\End(V^m)$. Since
$\pi_aU^{(m)}_j=U_j\pi_a$ and $U^{(m)}_ji_b=i_bU_j$, the computation of (e) gives
$\pi_a\cmt{U^{(m)}_j}Ti_b=\cmt{U_j}{T_{ab}}$. The gap of $U$ gives $Z_{ab}\in\End(V)$ commuting with $U$
with $\kappa\hsq{T_{ab}-Z_{ab}}\le h^{-1}\sum_j\hsq{\cmt{U_j}{T_{ab}}}$. The map $Z$ with
$(Zx)_a=\sum_bZ_{ab}x_b$ commutes with $U^{(m)}$ and satisfies $\pi_aZi_b=Z_{ab}$, so summing the $m^2$
inequalities gives $\kappa\hsq{T-Z}\le h^{-1}\sum_j\hsq{\cmt{U^{(m)}_j}T}$.

(f) The argument of (g) for two copies, with (a) to (e) for $V\oplus V$, proves (f).

The proof of (h) is given after \cref{prop:commuting-repair}.
\end{proof}

\begin{lemma}[Graphs]\label{lem:graph}
Let $V$ be an inner product space, $h\in\N$, $U=(U_1,\dots,U_h)$ a tuple of unitaries of $V$ and
$X,X'\in\End(V)$. The \emph{graph} of $X$ is the subspace $\Gr X=\{(v,Xv):v\in V\}$ of $V\oplus V$, the
image of the injective linear map $\gamma_X=i_1+i_2X$.
\begin{enumerate}[label=(\alph*)]
\item $\dim\Gr X=\dim V$ and $\dist{\Gr X}{\Gr{X'}}=2\rank(X-X')$.
\item $\dfc{\Ut}{\Gr X}=2\sum_j\rank\cmt{U_j}X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Applying $\pi_1$ shows that $\gamma_X$ is injective, so $\dim\Gr X=\dim V$. Two vectors $(v,Xv)$ and
$(v',X'v')$ are equal exactly when $v=v'\in\ker(X-X')$, so $\dim(\Gr X\cap\Gr{X'})=\dim\ker(X-X')$, and
rank and nullity give $\dist{\Gr X}{\Gr{X'}}=2\dim V-2\dim\ker(X-X')=2\rank(X-X')$.

(b) By \cref{lem:doubling}(d), $(U_j\oplus U_j)\Gr X=\Gr{U_jXU_j^{-1}}$, and
$X-U_jXU_j^{-1}=-\cmt{U_j}XU_j^{-1}$ has the rank of $\cmt{U_j}X$. So (a) gives
$\dist{\Gr X}{(U_j\oplus U_j)\Gr X}=2\rank\cmt{U_j}X$, and we sum over $j$.
\end{proof}

\begin{proposition}\label{prop:commuting-repair}
Under the gap hypotheses, for every $X\in\End(V)$ there is a $Z\in\End(V)$ that commutes with $U$
and satisfies
\[
\kappa h\rank(X-Z)\le4\sum_j\rank\cmt{U_j}X .
\]
\end{proposition}

\begin{proof}
By \cref{lem:doubling}(f), $\Ut$ has spectral gap $\kappa$, and \cref{prop:induction}(b) for $\Ut$,
$R=V\oplus V$ and $W=\Gr X$, with \cref{lem:graph}(b), gives a subspace $Y\le V\oplus V$ invariant under
$\Ut$ with
\[
\kappa h\,\dist{\Gr X}Y\le4\sum_j\rank\cmt{U_j}X .
\]
The subspace $i_2V$ is invariant under $\Ut$ by \cref{lem:doubling}(d). Put $K=Y\cap i_2V$ and
$Y_0=K^\perp\cap Y$; both are invariant (\cref{lem:standard}(d)), and $Y=K+Y_0$. The map $\pi_1$ is
injective on $Y_0$, since a $y\in Y_0$ with $\pi_1y=0$ lies in $i_2V$ (\cref{lem:doubling}(a)), hence
in $K\cap K^\perp=0$. So $Y_0$ is the graph of the linear map $\phi\colon H\to V$,
$\phi(\pi_1y)=\pi_2y$, on $H=\pi_1Y_0$, and $\dim H=\dim Y_0$. By \cref{lem:doubling}(d) and the
invariance of $Y_0$, the subspace $H$ is invariant under $U$ and $U_j\phi=\phi U_j$ on $H$. Put
$Z=\phi\Pj H\in\End(V)$, the extension of $\phi$ by $0$ on $H^\perp$; since $\Pj H$ commutes with $U$
(\cref{lem:standard}(d)), $Z$ commutes with $U$.

Every $y\in Y_0$ equals $(\pi_1y,Z\pi_1y)$, so $Y_0\le Y\cap\Gr Z$. As $\pi_1K=0$, $\pi_1Y=H$, and
$\pi_1$ is injective on $\Gr X$; hence
\[
\dim(Y\cap\Gr Z)\ge\dim Y_0=\dim H\ge\dim(\Gr X\cap Y).
\]
With $\dim\Gr X=\dim\Gr Z=\dim V$ (\cref{lem:graph}(a)) this gives $\dist Y{\Gr Z}\le\dist{\Gr X}Y$, and
the triangle inequality (\cref{lem:standard}(c)) and \cref{lem:graph}(a) give
\[
2\rank(X-Z)=\dist{\Gr X}{\Gr Z}\le\dist{\Gr X}Y+\dist Y{\Gr Z}\le2\dist{\Gr X}Y .
\]
Multiplying by $\kappa h>0$ and using the first display gives the assertion.
\end{proof}

\begin{proof}[Proof of \cref{lem:doubling}(h)]
By (g), $U^{(m)}$ has spectral gap $\kappa$, so the gap hypotheses hold for $V^m$, $h$, $U^{(m)}$ and
$\kappa$, and $\dim V^m=mN$. The three estimates are \cref{prop:induction}(b) for $R=V^m$,
\cref{prop:commuting-repair} and \cref{prop:expansion} for $U^{(m)}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{lem:gap}(c), \eqref{eq:gap} says that $U$, regarded as a tuple of unitaries of $\Vz$ with its
standard Hermitian inner product (\cref{def:notation}), has spectral gap $\kappa$, so the gap
hypotheses hold for $\Vz$, $h$, $U$ and $\kappa$. Since a matrix is its linear map of $\Vz$
(\cref{def:notation}), clauses (a), (b) and (c) are \cref{prop:induction}(b) for $R=\Vz$,
\cref{prop:commuting-repair} and \cref{prop:expansion}, divided by $\kappa h>0$ in (a) and (b).
\end{proof}

%% file: sections/consequences.tex

For two unitary representations, the commutant of their direct sum contains the intertwiners, and
\cref{prop:commuting-repair} applied to an off-diagonal block repairs almost intertwining maps. For
inner product spaces $E$ and $F$, let $E\oplus F$ be the inner product space of pairs $(x,y)$ with
$\ip{(x,y)}{(x',y')}=\ip x{x'}+\ip y{y'}$, with coordinate maps $\pi_E,\pi_F$ and inclusions
$i_E,i_F$; for unitaries $A$ of $E$ and $B$ of $F$, $A\oplus B$ is the unitary $(x,y)\mapsto(Ax,By)$
of $E\oplus F$, and for tuples $A=(A_1,\dots,A_h)$ and $B=(B_1,\dots,B_h)$ we write
$A\oplus B=(A_1\oplus B_1,\dots,A_h\oplus B_h)$.

\begin{corollary}\label{cor:intertwiners}
Let $E,F$ be inner product spaces, $h\in\N$ with $h>0$ and $\kappa\in\R$ with $\kappa>0$. In (a), (b)
and (c) let $A=(A_1,\dots,A_h)$ be a tuple of unitaries of $E$ and $B=(B_1,\dots,B_h)$ a tuple of
unitaries of $F$ such that $A\oplus B$ has spectral gap $\kappa$.
\begin{enumerate}[label=(\alph*)]
\item For every linear map $X\colon E\to F$ there is a linear map $Z\colon E\to F$ with $B_jZ=ZA_j$ for
every $j$ and
\[
\rank(X-Z)\le\frac4{\kappa h}\sum_j\rank(B_jX-XA_j).
\]
\item If every linear map $Z\colon E\to F$ with $B_jZ=ZA_j$ for every $j$ is $0$, then every linear
map $X\colon E\to F$ satisfies $\rank X\le\frac4{\kappa h}\sum_j\rank(B_jX-XA_j)$.
\item Suppose there is no triple $(Y,Y',e)$ consisting of a nonzero subspace $Y\le E$ invariant under
$A$ whose only subspaces invariant under $A$ are $0$ and $Y$, a subspace $Y'\le F$ invariant under
$B$, and a linear bijection $e\colon Y\to Y'$ with $e(A_jy)=B_je(y)$ for every $j$ and every $y\in Y$.
Then every linear map $X\colon E\to F$ satisfies $\rank X\le\frac4{\kappa h}\sum_j\rank(B_jX-XA_j)$.
\item Let $G$ be a group, $\pi$ and $\rho$ homomorphisms from $G$ to the groups of unitaries of $E$
and of $F$, and $s_1,\dots,s_h\in G$ elements that generate $G$ such that the tuple
$(\pi(s_j)\oplus\rho(s_j))_j$ has spectral gap $\kappa$. Then for every linear map $X\colon E\to F$
there is a linear map $Z\colon E\to F$ with $\rho(g)Z=Z\pi(g)$ for every $g\in G$ and
\[
\rank(X-Z)\le\frac4{\kappa h}\sum_j\rank(\rho(s_j)X-X\pi(s_j)).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Put $X'=i_FX\pi_E\in\End(E\oplus F)$. Since $\pi_E(A_j\oplus B_j)=A_j\pi_E$ and
$(A_j\oplus B_j)i_F=i_FB_j$, we have $\cmt{A_j\oplus B_j}{X'}=i_F(B_jX-XA_j)\pi_E$.
\Cref{prop:commuting-repair} for $E\oplus F$ and $A\oplus B$ gives a $Z'$ commuting with $A\oplus B$
with $\kappa h\rank(X'-Z')\le4\sum_j\rank\cmt{A_j\oplus B_j}{X'}$. The map $Z=\pi_FZ'i_E$ satisfies
$B_jZ=ZA_j$ and $X-Z=\pi_F(X'-Z')i_E$, and since $\rank(fgk)\le\rank g$ for linear maps $f,g,k$, we get
$\rank(X-Z)\le\rank(X'-Z')$ and $\rank\cmt{A_j\oplus B_j}{X'}\le\rank(B_jX-XA_j)$; we divide by
$\kappa h>0$.

(b) The map $Z$ of (a) is $0$.

(c) By (b) it suffices to show that every $Z\colon E\to F$ with $B_jZ=ZA_j$ for every $j$ is $0$. If
$Z\ne0$, then $\ker Z$ is invariant under $A$, hence so is $K=(\ker Z)^\perp\ne0$
(\cref{lem:standard}(d)). A nonzero invariant $Y\le K$ of least dimension has only $0$ and $Y$ as
invariant subspaces, $Z$ is injective on $Y$ since $Y\cap\ker Z\le K\cap K^\perp=0$, and $Y'=ZY$ is
invariant under $B$; so $(Y,Y',Z|_Y)$ is a triple that the hypothesis excludes.

(d) Let $Z$ be the map of (a) for $A_j=\pi(s_j)$ and $B_j=\rho(s_j)$. The set of $g\in G$ with
$\rho(g)Z=Z\pi(g)$ contains $1$ and $s_1,\dots,s_h$ and is closed under products and, multiplying
$\rho(g)Z=Z\pi(g)$ by $\rho(g)^{-1}$ on the left and $\pi(g)^{-1}$ on the right, under inverses; so it is a
subgroup containing a generating set, hence equal to $G$.
\end{proof}

\section{Kazhdan groups, examples and limitations}\label{sec:consequences}

Property~(T) supplies the hypothesis of \cref{lem:gap}(b) for every finite-dimensional unitary
representation at once. For a group $G$, a finite subset $Q\subseteq G$ and $\alpha\in\R$, the pair
$(Q,\alpha)$ is a \emph{Kazhdan pair} if $\alpha>0$ and for every complete real inner product space
$H$, every homomorphism $\rho$ from $G$ to the group of surjective linear isometries of $H$ and every
$x\in H$ with $\nrm x=1$ and $\nrm{\rho(q)x-x}<\alpha$ for every $q\in Q$ there is a $y\in H$ with
$y\ne0$ and $\rho(g)y=y$ for every $g\in G$. A \emph{unitary representation} of $G$ on an inner
product space $E$ is a homomorphism from $G$ to the group of unitaries of $E$.

\begin{corollary}\label{cor:kazhdan}
Let $G$ be a group, $(Q,\alpha)$ a Kazhdan pair for $G$, $h\in\N$ with $h>0$, and $s_1,\dots,s_h\in G$
such that every $q\in Q$ equals $s_j$ for some $j$.
\begin{enumerate}[label=(\alph*)]
\item For every inner product space $E$ and every unitary representation $U$ of $G$ on $E$, the
tuple $U_s=(U(s_1),\dots,U(s_h))$ has spectral gap $\alpha^2/h$.
\item For every inner product space $E$ and every unitary representation $U$ of $G$ on $E$, with
$N=\dim E$: every subspace $W\le E$ has a subspace $Y\le E$ with $U(g)Y\subseteq Y$ for every
$g\in G$ and $\dist WY\le(2/\alpha^2)\dfc{U_s}W$; and every subspace $W\le E$ with
$N\dim(W\cap Y)\le\dim W\dim Y$ in $\N$ for every subspace $Y\le E$ invariant under $U_s$ satisfies
\[
\alpha^2\dim W\,(N-\dim W)\le N\,\dfc{U_s}W .
\]
\item For all inner product spaces $E,F$, all unitary representations $\pi$ on $E$ and $\rho$ on $F$
and every linear map $X\colon E\to F$ there is a linear map $Z\colon E\to F$ with $\rho(g)Z=Z\pi(g)$
for every $g\in G$ and
\[
\rank(X-Z)\le\frac4{\alpha^2}\sum_j\rank(\rho(s_j)X-X\pi(s_j)).
\]
\item Let $\pi$ and $\rho$ be unitary representations on inner product spaces $E$ and $F$, and
assume that every linear map $Z\colon E\to F$ with $\rho(g)Z=Z\pi(g)$ for every $g\in G$ is $0$. Then
every linear map $X\colon E\to F$ satisfies
$\rank X\le\frac4{\alpha^2}\sum_j\rank(\rho(s_j)X-X\pi(s_j))$.
\item For every complete real inner product space $H$, every homomorphism $\rho$ from $G$ to the group
of surjective linear isometries of $H$ and every $x\in H$ with $\rho(q)x=x$ for every $q\in Q$, we
have $\rho(g)x=x$ for every $g\in G$.
\item The set $Q$ generates $G$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The maps $c_g(T)=U(g)\,T\,U(g)^{-1}$ form a representation of $G$ on $\End(E)$ that preserves the
Hilbert--Schmidt inner product (\cref{lem:standard}(a)). We regard $\End(E)$ as a real inner product
space with the real part of that inner product, whose norm is $\nrm T_2=(\hsq T)^{1/2}$; it is complete, being finite dimensional. Let
$T\ne0$ be orthogonal to every map commuting with $U_s$. A vector fixed by every $c_g$ commutes with
every $U(s_j)$, so $T$ lies in the orthogonal complement $M$ of the fixed vectors; $M$ is closed and
mapped into itself by every $c_g$, and the representation on $M$ has no fixed vector other than $0$.
The Kazhdan property applied to $T/\nrm{T}_2$ in $M$ gives a $q\in Q$ with
$\alpha\nrm{T}_2\le\nrm{c_q(T)-T}_2$. Writing $q=s_j$ and squaring, which is allowed as $\alpha>0$, gives
$\alpha^2\hsq T\le\hsq{U(s_j)TU(s_j)^{-1}-T}$, the hypothesis of \cref{lem:gap}(b), which gives the
spectral gap $\alpha^2/h$.

(e) Let $F$ be the closed subspace of vectors fixed by every $\rho(g)$ and $y=x-x_F$, where $x_F$ is
the orthogonal projection of $x$ onto $F$. Then $y$ lies in the complete space $F^\perp$, which every
$\rho(g)$ maps into itself and on which no vector other than $0$ is fixed by $G$, and $\rho(q)y=y$ for
$q\in Q$. If $y\ne0$, the Kazhdan property for $y/\nrm y$ in $F^\perp$ gives a nonzero fixed vector in
$F^\perp$, which is impossible; so $x=x_F$ is fixed by $G$.

(b) With $\kappa=\alpha^2/h>0$, so that $\kappa h=\alpha^2$, (a) gives the gap hypotheses for $E$, $h$,
$U_s$ and $\kappa$; \cref{prop:induction}(b) for $R=E$ gives a $Y$ invariant under $U_s$ with the
bound, and \cref{prop:expansion} gives the second assertion. By \cref{lem:standard}(d), $\Pj Y$
commutes with every $U(s_j)$, so $c_q(\Pj Y)=\Pj Y$ for $q\in Q$, and (e) for the real inner product
space $\End(E)$ of (a) gives $c_g(\Pj Y)=\Pj Y$, hence $U(g)Y\subseteq Y$, for every $g\in G$.

(c) The map $g\mapsto\pi(g)\oplus\rho(g)$ is a unitary representation of $G$ on $E\oplus F$, so by (a)
the tuple $(\pi(s_j)\oplus\rho(s_j))_j$ has spectral gap $\alpha^2/h>0$, and \cref{cor:intertwiners}(a)
with $\kappa h=\alpha^2$ gives a $Z$ with the bound and $\rho(s_j)Z=Z\pi(s_j)$ for every $j$. Then
$i_FZ\pi_E$ commutes with $\pi(q)\oplus\rho(q)$ for $q\in Q$, so by (e) for the conjugation
representation of (a) on $\End(E\oplus F)$ it commutes with every $\pi(g)\oplus\rho(g)$, which gives
$\rho(g)Z=Z\pi(g)$.

(d) The map $Z$ of (c) is $0$.

(f) Let $L$ be the subgroup generated by $Q$, and let $G$ act on the real Hilbert space of
square-summable real functions on the set $G/L$ of cosets by $(gf)(c)=f(g^{-1}c)$. The indicator
function of the coset $L$ is fixed by every $q\in Q$, since $qL=L$, so by (e) it is fixed by every
$g\in G$; hence $gL=L$ and $g\in L$.
\end{proof}

The following examples concern the constants of \cref{thm:main} and a converse under
amplification.

\begin{proposition}\label{prop:sharpness}
Let $N=2$, $h=1$, $U_1=\diag(1,-1)\in\Mat2$, $U=(U_1)$, $W=\C(1,1)\le\Vz$ and $X\in\Mat2$ the matrix
with $X_{01}=1$ and all other entries $0$.
\begin{enumerate}[label=(\alph*)]
\item Every $T\in\Mat2$ has a $Z\in\Mat2$ with $U_1Z=ZU_1$ and $4\fro{T-Z}\le\fro{U_1T-TU_1}$; that
is, $U$ satisfies \eqref{eq:gap} with $\kappa=4$.
\item $\dist W{U_1W}=2$, and $\dist WY\ge1$ for every subspace $Y\le\Vz$ invariant under $U$. Hence
for every real $c_1<2$ every such $Y$ satisfies $\frac{c_1}4\dist W{U_1W}<\dist WY$.
\item $\rank(U_1X-XU_1)=1$, and $\rank(X-Z)\ge1$ for every $Z\in\Mat2$ with $U_1Z=ZU_1$. Hence for
every real $c_2<4$ every such $Z$ satisfies $\frac{c_2}4\rank(U_1X-XU_1)<\rank(X-Z)$.
\item $W$ satisfies \eqref{eq:S}, and $4\dim W\,(2-\dim W)=2\dist W{U_1W}$, that is, the two sides
of \eqref{eq:M3} with $\kappa=4$ are equal.
\item $2\dim(W\cap Y)\le\dim Y$ for every subspace $Y\le\Vz$ invariant under $U$, and
$4\dim W=2\dist W{U_1W}$.
\item For every real $\kappa>0$ there is a $\theta\in\R$ with $0<\theta<\pi$ such that
$U_\theta=\diag(1,e^{i\theta})$ has the following two properties. For every $m\ge1$, let
$U_\theta^{(m)}$ be the matrix with rows and columns indexed by $\nset2\times\nset m$ whose entry at
$((a,k),(b,l))$ is $(U_\theta)_{ab}$ if $k=l$ and $0$ otherwise; then every complex matrix $X'$ indexed
in the same way has a $Z'$ with $U_\theta^{(m)}Z'=Z'U_\theta^{(m)}$ and
$\rank(X'-Z')\le\rank(U_\theta^{(m)}X'-X'U_\theta^{(m)})$. And the tuple $(U_\theta)$ does not satisfy
\eqref{eq:gap} with $N=2$, $h=1$ and this $\kappa$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a diagonal matrix $D=\diag(d)$, $(DT-TD)_{ab}=(d_a-d_b)T_{ab}$; so a matrix commuting with
$D$ vanishes at $(a,b)$ whenever $d_a\ne d_b$. (a) Let $Z$ be the diagonal part of $T$; then
$\fro{T-Z}=\abs{T_{01}}^2+\abs{T_{10}}^2$ and $\fro{U_1T-TU_1}=4\fro{T-Z}$.

(b) $U_1W=\C(1,-1)$ meets $W$ in $0$, so $\dist W{U_1W}=2$. An invariant $Y$ that contains $(1,1)$
contains $(1,-1)$ and is $\Vz$; otherwise $W\cap Y=0$. In both cases $\dist WY\ge1$, and
$\frac{c_1}4\cdot2<1$.

(c) $U_1X-XU_1=2X$ has rank $1$, and $(X-Z)_{01}=1$ for every $Z$ commuting with $U_1$.

(d) and (e) follow from the two cases of (b), with $\dim W=1$.

(f) Take $\theta=\min(1,\sqrt\kappa/2)$ and put $e=e^{i\theta}\ne1$. The matrix $U_\theta^{(m)}$ is
diagonal with entry $1$ at $(0,k)$ and $e$ at $(1,k)$. Let $Z'$ agree with $X'$ at the entries
$((a,k),(b,l))$ with $a=b$ and vanish elsewhere. Then $Z'$ commutes with $U_\theta^{(m)}$, and
$U_\theta^{(m)}X'-X'U_\theta^{(m)}=D(X'-Z')$ for the invertible diagonal matrix $D$ with entries $1-e$
at $(0,k)$ and $e-1$ at $(1,k)$, so both sides of the rank inequality are equal. For $T=X$ every $Z$
commuting with $U_\theta$ is diagonal, so $\fro{X-Z}\ge1$, while
$\fro{U_\theta X-XU_\theta}=\abs{1-e}^2\le\theta^2<\kappa$.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:main}] \path{Statements.CommutantRankStability}, \path{commutantRankStability}, \path{euclideanEquiv}, \path{matrixOperator}, \path{unitaryIsometry}, \path{toEuclideanSubspace}, \path{unitaryFamily}, \path{matrixOperator_apply}, \path{matrixOperator_mul}, \path{matrixOperator_sub}, \path{matrixOperator_one}, \path{matrixOperator_surjective}, \path{inner_euclidean}, \path{inner_matrixOperator_unitary}, \path{commutator_unitaryIsometry}, \path{hilbertSchmidtNormSq_matrixOperator}, \path{finrank_range_matrixOperator}, \path{toEuclideanSubspace_map_euclideanEquiv}, \path{finrank_toEuclideanSubspace}, \path{toEuclideanSubspace_inf}, \path{subspaceDistance_toEuclideanSubspace}, \path{toEuclideanSubspace_map}, \path{unitaryFamily_apply}, \path{isInvariantUnder_iff}, \path{R0336}, \path{thm_main}, \path{matrixOperator_injective}, in \path{B0139/Statements/Main.lean}, \path{B0139/Commutant/Matrix.lean}, \path{B0139/Verify.lean}, \path{P0048/Theorems.lean}, \path{P0048/Gap.lean}
\item[\cref{cor:irreducible}] \path{cor_irreducible}, \path{cor_irreducible_half}, \path{cor_half_density}, \path{cor_irreducible_half_of_displacement}, \path{cor_irreducible_max_of_displacement}, \path{cor_irreducible_max_half_of_displacement}, \path{deviation_eq_zero_of_irreducible}, \path{finrank_sup_map_sub}, \path{sum_finrank_sup_map_sub}, in \path{P0048/Irreducible.lean}
\item[\cref{def:notation}] \path{Statements.frobeniusNormSq}, \path{Statements.subspaceDist}, \path{Statements.IsInvariantSubspace}, \path{hilbertSchmidtNormSq}, \path{hilbertSchmidtInner}, \path{subspaceDistance}, \path{projectionOnto}, \path{IsInvariantUnder}, \path{IsCommuting}, \path{commutant}, \path{commutator}, \path{mapDefect}, \path{HasSpectralGap}, \path{projectionTo}, in \path{B0139/Statements/Main.lean}, \path{B0139/Commutant/HilbertSchmidt.lean}, \path{B0139/Commutant/Subspace.lean}, \path{B0139/Commutant/Unitary.lean}, \path{B0139/Commutant/Restrict.lean}
\item[\cref{lem:standard}] \path{sum_norm_sq_inner}, \path{sum_norm_sq_apply_eq_adjoint}, \path{hilbertSchmidtNormSq_eq_sum}, \path{sum_inner_apply_eq_adjoint}, \path{hilbertSchmidtInner_eq_sum}, \path{hilbertSchmidtNormSq_nonneg}, \path{hilbertSchmidtInner_self}, \path{hilbertSchmidtNormSq_adjoint}, \path{hilbertSchmidtInner_adjoint}, \path{hilbertSchmidtInner_conj}, \path{hilbertSchmidtNormSq_neg}, \path{hilbertSchmidtInner_add_right}, \path{hilbertSchmidtInner_sub_right}, \path{hilbertSchmidtInner_smul_right}, \path{hilbertSchmidtNormSq_add}, \path{hilbertSchmidtNormSq_sub}, \path{hilbertSchmidtInner_comp_left}, \path{hilbertSchmidtNormSq_comp_le_left}, \path{hilbertSchmidtNormSq_comp_left}, \path{hilbertSchmidtNormSq_comp_le_right}, \path{hilbertSchmidtNormSq_comp_isometryEquiv}, \path{hilbertSchmidtInner_id_comp}, \path{hilbertSchmidtInner_id_comp_comm}, \path{hilbertSchmidtEmbedding}, \path{inner_hilbertSchmidtEmbedding}, \path{exists_inner_sub_eq_zero}, \path{hilbertSchmidtInner_adjoint_right}, \path{hilbertSchmidtNormSq_eq_zero}, \path{finrank_map_isometry}, \path{mapDefect_nonneg}, \path{mapDefect_map}, \path{isInvariantUnder_bot}, \path{isInvariantUnder_top}, \path{IsInvariantUnder.inf}, \path{IsInvariantUnder.sup}, \path{IsInvariantUnder.orthogonal}, \path{IsInvariantUnder.map_eq}, \path{IsInvariantUnder.symm_mem}, \path{IsInvariantUnder.isCommuting_projectionOnto}, \path{isCommuting_id}, \path{IsCommuting.comp}, \path{IsCommuting.symm_apply}, \path{IsCommuting.adjoint}, \path{exists_commutant_orthogonal}, \path{commutant_orthogonal_unique}, \path{commutant_orthogonal_adjoint}, \path{subspaceDistance_comm}, \path{subspaceDistance_nonneg}, \path{subspaceDistance_triangle}, \path{subspaceDistance_map}, \path{subspaceDistance_isometry}, \path{hilbertSchmidtNormSq_smul}, \path{hilbertSchmidtNormSq_id}, \path{IsCommuting.sub}, \path{IsCommuting.smul}, \path{IsCommutantProjection}, \path{exists_isCommutantProjection}, \path{IsCommutantProjection.norm_sq_sub_le}, \path{subspaceDistance_eq_zero_iff}, \path{IsCommutantProjection.trace_eq}, in \path{B0139/Commutant/HilbertSchmidt.lean}, \path{B0139/Commutant/Unitary.lean}, \path{B0139/Commutant/Subspace.lean}, \path{B0139/Commutant/Layers.lean}, \path{B0139/Commutant/Expectation.lean}, \path{P0048/Standard.lean}
\item[\cref{lem:gap}] \path{cor_gap_iff_orthogonal}, \path{cor_gap_of_displacement}, \path{cor_gap_matrix_iff}, \path{commutator_sub_of_isCommuting}, \path{hilbertSchmidtNormSq_zero}, \path{conj_sub_eq_commutator_comp}, \path{matrixOperator_injective}, \path{isCommuting_matrixOperator_iff}, \path{matrixOperator}, \path{matrixOperator_surjective}, \path{hilbertSchmidtNormSq_matrixOperator}, \path{commutator_unitaryIsometry}, \path{unitaryFamily}, in \path{P0048/Gap.lean}, \path{B0139/Commutant/Matrix.lean}
\item[\cref{lem:proj-compare}] \path{hilbertSchmidtInner_projectionOnto}, \path{hilbertSchmidtNormSq_projectionOnto_sub_le}, \path{hilbertSchmidtNormSq_projectionOnto}, \path{hilbertSchmidtNormSq_comp_projectionOnto_le}, \path{projectionOnto_apply_mem}, \path{projectionOnto_eq_self}, \path{projectionOnto_comp_self}, \path{adjoint_projectionOnto}, \path{norm_projectionOnto_le}, \path{inner_sub_projectionOnto_eq_zero}, \path{starProjection_eq_of_mem}, \path{projectionOnto_map_isometry}, \path{hilbertSchmidtNormSq_commutator_projectionOnto}, in \path{B0139/Commutant/Subspace.lean}, \path{B0139/Commutant/Unitary.lean}
\item[\cref{prop:exact-loss}] \path{spectralGap_projection_bound}, \path{deviation}, \path{IsCommutantProjection.facts}, \path{hilbertSchmidtInner_id_projectionOnto}, in \path{B0139/Commutant/Lower.lean}, \path{B0139/Commutant/Expectation.lean}
\item[\cref{lem:weighted-minors}] \path{det_mul_eq_sum}, \path{gramMatrix}, \path{gramDeterminant}, \path{coordinateMatrix}, \path{weightedMinorSum}, \path{det_conjTranspose_diagonal_mul}, \path{det_conjTranspose_diagonal_mul_square}, \path{gramMatrix_eq_of_inner}, \path{gramDeterminant_eq_weightedMinorSum}, \path{gramDeterminant_eq_prod_mul}, \path{inner_eq_sum_orthonormalBasis}, \path{gramDeterminant_eq_minorSum}, \path{gramMatrix_combination}, \path{gramDeterminant_combination}, \path{gramMatrix_orthonormal}, \path{gramDeterminant_orthonormal}, \path{minorWeight}, \path{weightedMinorSum_eq}, \path{minorWeight_nonneg}, in \path{B0034/Height/CauchyBinet.lean}, \path{B0139/Commutant/Gram.lean}, \path{B0139/Commutant/Descent.lean}
\item[\cref{prop:gram-lower}] \path{IsAdmissible}, \path{flagFrames}, \path{admissibleMinorSum}, \path{frameBasis}, \path{frameBasis_apply}, \path{lowerAnnihilator}, \path{mem_lowerAnnihilator}, \path{card_lt_subtype}, \path{finrank_lowerAnnihilator_le}, \path{lowerAnnihilator_invariant}, \path{coordinateMatrix_mulVec}, \path{rank_coordinateMatrix}, \path{admissibleMinorSum_pos}, \path{isCompact_flagFrames}, \path{continuous_admissibleMinorSum}, \path{exists_admissibleMinorSum_lower_bound}, \path{lowerCount}, \path{lowerCount_zero}, \path{lowerCount_succ}, \path{lowerCount_of_le}, \path{indicatorWeight}, \path{sum_indicatorWeight}, \path{abel_nonneg}, \path{abel_admissible}, \path{pivotRows}, \path{rowSpan}, \path{pivotSpan}, \path{mem_pivotRows}, \path{finrank_sup_span_singleton}, \path{image_lt_succ}, \path{rowSpan_pivot}, \path{rowSpan_eq_span_rows}, \path{pivotRows_card}, \path{pivotRows_linearIndependent}, \path{det_pivot_ne_zero}, \path{eq_of_inner_basis}, \path{inner_eq_zero_of_commute}, \path{gram_lower_bound}, in \path{B0139/Commutant/Capacity.lean}, \path{B0139/Commutant/Pivot.lean}, \path{B0139/Commutant/Spectral.lean}, \path{B0139/Commutant/Semistable.lean}
\item[\cref{prop:descent}] \path{exists_descent'}, \path{gramDeterminant_spectralScaling_le'}, \path{sum_eigenvalues_eq}, \path{sum_sq_eigenvalues_eq}, \path{sum_eigenvalues_mul_eq}, \path{exp_le_one_add_add_sq}, \path{sum_minorWeight_of_orthonormal}, \path{sum_minorWeight_mem}, \path{sum_minorWeight_mul_sum}, \path{spectralScaling}, \path{spectralScalingEquiv}, \path{spectralScaling_apply}, \path{inner_spectralScaling}, \path{spectralScaling_apply_basis}, \path{inner_spectralScaling_spectralScaling}, \path{spectralScaling_comp}, \path{spectralScaling_one}, \path{spectralScalingEquiv_apply}, \path{spectralScaling_commute}, in \path{P0048/Descent.lean}, \path{B0139/Commutant/Scaling.lean}, \path{B0139/Commutant/Descent.lean}, \path{B0139/Commutant/Spectral.lean}
\item[\cref{prop:expansion}] \path{semistable_mapDefect}, in \path{B0139/Commutant/Lower.lean}
\item[\cref{lem:layers}] \path{projectionOnto_orthogonal_eq_zero}, \path{sub_projectionOnto_orthogonal_mem}, \path{finrank_eq_map_add_inf}, \path{map_projectionOnto_le}, \path{finrank_inf_sup_layers}, \path{finrank_sup_orthogonal}, \path{subspaceDistance_isometry}, \path{mapDefect_layers}, in \path{B0139/Commutant/Layers.lean}
\item[\cref{prop:induction}] \path{invariant_subspace_approximation}, \path{exists_top_subspace}, \path{semistable_mapDefect_of_le}, \path{HasSpectralGap.restrict}, \path{restrictIsometry}, \path{restrictIsometry_apply}, \path{restrictFamily}, \path{restrictFamily_apply}, \path{projectionTo_subtype}, \path{adjoint_subtype}, \path{adjoint_projectionTo}, \path{norm_projectionTo_le}, \path{projectionTo_isometry}, \path{hilbertSchmidtNormSq_conj_restrict}, \path{hilbertSchmidtNormSq_compress_le}, \path{finrank_map_subtype}, \path{subspaceDistance_map_subtype}, \path{map_restrictFamily}, \path{mapDefect_restrict}, \path{isInvariantUnder_map_subtype}, in \path{B0139/Commutant/Induction.lean}, \path{B0139/Commutant/Layers.lean}, \path{B0139/Commutant/Restrict.lean}
\item[\cref{lem:doubling}] \path{prodEquiv}, \path{firstProjection}, \path{secondProjection}, \path{firstInclusion}, \path{secondInclusion}, \path{diagonalIsometry}, \path{diagonalFamily}, \path{blockSum}, \path{inner_prod_eq}, \path{norm_sq_prod_eq}, \path{firstProjection_firstInclusion}, \path{firstProjection_secondInclusion}, \path{secondProjection_firstInclusion}, \path{secondProjection_secondInclusion}, \path{firstInclusion_add_secondInclusion}, \path{eq_of_projections}, \path{adjoint_firstInclusion}, \path{adjoint_secondInclusion}, \path{adjoint_firstProjection}, \path{adjoint_secondProjection}, \path{hilbertSchmidtNormSq_into_prod}, \path{hilbertSchmidtNormSq_prod}, \path{firstProjection_diagonalIsometry}, \path{secondProjection_diagonalIsometry}, \path{diagonalIsometry_firstInclusion}, \path{diagonalIsometry_secondInclusion}, \path{block_commutator}, \path{HasSpectralGap.diagonal}, \path{cor_copies_gap}, \path{cor_copies}, \path{copiesFamily}, \path{diagCopies}, \path{copyProj}, \path{copyIncl}, \path{adjoint_copyIncl}, \path{adjoint_copyProj}, \path{hilbertSchmidtNormSq_into_copies}, \path{hilbertSchmidtNormSq_copies}, \path{diagCopies_copyIncl}, \path{copies_block_commutator}, \path{finrank_copies}, in \path{B0139/Commutant/Product.lean}, \path{P0048/Copies.lean}
\item[\cref{lem:graph}] \path{graphMap}, \path{graph}, \path{graphMap_injective}, \path{finrank_graph}, \path{graph_inf_graph}, \path{subspaceDistance_graph}, \path{map_graph}, \path{finrank_range_sub_conjugate}, \path{mapDefect_graph}, in \path{B0139/Commutant/Graph.lean}
\item[\cref{prop:commuting-repair}] \path{exists_commuting_rank_le}, \path{isInvariantUnder_range_secondInclusion}, in \path{B0139/Commutant/Graph.lean}
\item[\cref{cor:intertwiners}] \path{cor_intertwiner}, \path{cor_intertwiner_disjoint}, \path{cor_intertwiner_no_common}, \path{cor_intertwiner_group}, \path{intertwiner_eq_zero}, \path{intertwining_of_closure}, \path{sumIsometry}, \path{sumFamily}, \path{sumFst}, \path{sumSnd}, \path{sumInl}, \path{sumInr}, \path{finrank_range_comp_comp_le}, \path{restrictFamily}, in \path{P0048/Intertwiner.lean}, \path{B0139/Commutant/Restrict.lean}
\item[\cref{cor:kazhdan}] \path{cor_kazhdan_gap}, \path{cor_kazhdan}, \path{cor_kazhdan_invariant}, \path{cor_kazhdan_intertwiner_of_mem}, \path{cor_kazhdan_disjoint_of_mem}, \path{fixed_of_kazhdan}, \path{fixed_of_kazhdan_complex}, \path{intertwining_of_kazhdan}, \path{exists_moved_of_kazhdan}, \path{conjEquiv}, \path{hilbertSchmidtNormSq_conjEquiv}, \path{hsEquiv}, \path{norm_hsEquiv_sq}, \path{inner_hsEquiv}, \path{conjAction}, \path{conjAction_hsEquiv}, \path{sumRep}, \path{closure_eq_top_of_isKazhdanPair}, \path{lpPermute}, \path{quotientRep}, \path{GroupApproximation.IsKazhdanPair}, \path{GroupApproximation.IsKazhdanPair.exists_moved_mul_norm_of_noInvariant}, \path{GroupApproximation.KazhdanFixedSpace.fixedSubspace}, \path{GroupApproximation.KazhdanFixedSpace.movingRepresentation}, \path{GroupApproximation.KazhdanFixedSpace.movingRepresentation_hasNoInvariantVectors}, in \path{P0048/Kazhdan.lean}, \path{P0048/Generate.lean}, \path{GroupApproximation/Kazhdan/Kazhdan.lean}, \path{GroupApproximation/Kazhdan/KazhdanFixedSpace.lean}
\item[\cref{prop:sharpness}] \path{sharpU}, \path{sharpW}, \path{sharpX}, \path{sharpU_zero_eq}, \path{sharp_gap}, \path{sharp_subspace}, \path{sharp_matrix}, \path{sharp_semistable}, \path{sharp_half_density}, \path{thm_main_sharp_a}, \path{thm_main_sharp_b}, \path{sharp_cases}, \path{diag_comm_apply}, \path{offdiag_eq_zero_of_commute}, \path{phaseU}, \path{phase_ne_one}, \path{norm_one_sub_phase_sq_le}, \path{phase_amplified_stable}, \path{converse_fails}, in \path{P0048/Sharpness.lean}
\end{itemize}
\end{small}